\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[textwidth=6.05in,textheight=8.55in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Jouni Helminen},pdftitle={Differential Transcendence After Factorial Division}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\LL}{\mathcal L}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\re}{\operatorname{Re}}

\title{\Large\bfseries Differential Transcendence After Factorial Division\\[5pt]\large Partitions, meromorphic functions and quasimodular forms}
\author{Jouni Helminen\\[2pt]\small Independent Researcher\\[-1pt]\small\href{mailto:jouni@helminen.co}{\texttt{jouni@helminen.co}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The partition series $\sum_{n\ge0}p(n)z^n/n!$ satisfies no algebraic differential
equation over $\C(z)$. This answers \mbox{Bostan and Jim\'enez-Pastor's Question~6}.

We establish the Pak--Yeliussizov conjecture (Problem~2.4, ICM 2018) for
ordinary factorial division $Bf(z)=\sum_{n\ge0}a(n)z^n/n!$ across meromorphic,
automorphic, and exponential settings.
For any function $f$ meromorphic on $\C$ and regular at zero, infinitely many
poles force $Bf$ to be differentially transcendental over $\C(z)$ (covering,
after subtraction of principal parts at zero where necessary,
$\tan,\sec$, Bernoulli germs, Weierstrass $\wp_\Lambda$, Jacobi elliptic
functions, and every nonrational meromorphic solution of Painlev\'e~I, II, or
IV); in particular, a simply periodic meromorphic function of exponential type
has differentially algebraic $Bf$ if and only if it is a trigonometric
polynomial (hence $D$-finite).
In the automorphic setting, every nonconstant scalar holomorphic or weakly
holomorphic modular or quasimodular form of weight $k\in\frac12\mathbb Z$ with
a finite-order multiplier system on a finite-index subgroup of
$\mathrm{SL}_2(\mathbb Z)$, as well as every nonconstant polynomial in
$E_2,E_4,E_6$, has differentially transcendental Borel transform; in the
holomorphic case we classify all forms whose positive Fourier exponents meet
only finitely many square classes as derivatives of unary theta series.
For ordinary factorial division of exponential compositions $g(e^{\alpha z})$
($\alpha\ne0$) with $g$ entire (or more generally with Taylor coefficients
satisfying $\sum_{k\ge1}|c_k|e^{a\sqrt k}<\infty$ for some $a>0$),
differential transcendence holds whenever the positive Taylor support of $g$
meets infinitely many square classes (in particular for every nonpolynomial
entire $D$-finite $g$, yielding differential transcendence of the doubly
factorial Bell series $\sum_{n\ge0}B_n w^n/(n!)^2$).
Furthermore, the Borel transforms of $E_2,E_4,E_6$ are jointly differentially
algebraically independent over $\C(z)$, with exact criteria for holomorphic
integral-weight quasimodular families in a common unshifted Fourier variable,
entire $D$-finite outer compositions, and finite unions of quadratic grids
$adj^2+c$ with eventually quasipolynomial weights.
Both the meromorphic pole theorem and the partition theorem are unconditionally
machine-checked in Lean~4.36.0 (\texttt{leanchecker -{}-fresh}, standard
axioms only, with no external transcendence hypothesis on~$\pi$).
\end{abstract}

\noindent{\small\emph{2020 Mathematics Subject Classification.}
11F11, 11F37, 12H05, 30D30, 34M55, 05A15.\par
\noindent\emph{Keywords.} Differential transcendence, Borel transforms,
quasimodular forms, unary theta series, Painlev\'e equations.\par}

\section{Introduction and main theorems}
The ordinary partition series $P(q)=\prod_{m\ge1}(1-q^m)^{-1}$
satisfies an algebraic differential equation. Indeed,
$qP'/P=(1-E_2)/24$, and Ramanujan's equations close under
differentiation on the field generated by $q,E_2,E_4,E_6$.
What happens if we divide each coefficient by its index factorial?

The resulting series converges on the whole plane. The natural boundary
of $P$ has disappeared, yet the new function satisfies no algebraic
differential equation. We shall see where the obstruction went.
A logarithmic singularity appears in an auxiliary function recovered
from the growth of the entire series along the positive real axis.

\paragraph{The question.}
For a convergent germ put
\[
 f(q)=\sum_{n\ge0}a(n)q^n,\qquad
 Bf(z)=\sum_{n\ge0}a(n)\frac{z^n}{n!}.
\]
We call this entire function the Borel transform or exponential
generating function (EGF). A function is differentially algebraic (DA)
if it satisfies a nonzero polynomial relation over $\C(z)$ among
finitely many consecutive derivatives starting with order zero.
Otherwise it is differentially transcendental (DT).
The Pak--Yeliussizov conjecture, posed by Pak at the 2018 ICM
\cite[Problem~2.4]{Pak}, takes the following form in Bostan and
Jim\'enez-Pastor \cite[Conjecture~3]{bjp}. If $f$ and $Bf$ are both DA,
then both are $D$-finite, that is, each satisfies a nontrivial linear
differential equation over the rational function field. Indeed
$D$-finiteness is equivalent to a polynomial recurrence for the
coefficients, a property invariant under factorial division.
The Bell numbers illustrate why both hypotheses matter. Their ordinary
series is differentially transcendental even as a formal series
\cite{klazar,bdr}, but their EGF is $\exp(e^z-1)$ and is DA.
Section~6.8 follows the sequence through one more factorial division.

Theorems~1, 2 and~4 establish the conjecture for the meromorphic,
modular and exponential classes specified below. A meromorphic function with infinitely many
poles cannot be $D$-finite, since its poles would have to be zeros
of the leading polynomial of a linear equation. Section~2 proves
the ordinary-to-exponential implication directly.

\paragraph{Poles.}
A single pole gives an exponential times a polynomial after factorial
division. Finitely many poles can therefore be removed at the cost
of a $D$-finite summand. Infinitely many poles have the opposite effect.

\begin{theorem}\label{poles}
If $f$ is meromorphic on $\C$, regular at zero and has infinitely
many poles, then $Bf$ is DT. No growth, periodicity or uniform
multiplicity hypothesis is required.
\end{theorem}
\begin{corollary}
After subtraction of any principal part at zero, the conclusion
holds for $\tan,\sec,\tanh,\operatorname{sech}$, for
$q/(e^q-1)$ and $1/(e^q-1)-1/q$, for $\wp_\Lambda$ on every lattice
and every nonconstant elliptic function, for Jacobi
$\mathrm{sn},\mathrm{cn},\mathrm{dn}$ with parameter $m\notin\{0,1\}$,
and for $y(z+z_0)$ at every regular point $z_0$ of any nonrational
globally meromorphic solution $y$ of Painlev\'e~I, II or IV, for all
values of the parameters. At a pole at zero the same conclusion
holds for $y-\operatorname{PP}_0(y)$, where $\operatorname{PP}_0$
denotes the finite principal part.
\end{corollary}

\paragraph{Cusps.}
The partition series has no meromorphic continuation across the unit
circle. Here modular transformations supply the local information
that principal parts supplied in the plane.

For a scalar form on a finite-index subgroup of $\mathrm{SL}_2(\mathbb Z)$
use an integral width $H$ at infinity or a positive integral multiple.
Write $q=e^{2\pi i\tau/H}$ and $F=q^\alpha\sum_{n\ge n_0}a(n)q^n$
with rational $\alpha$. The EGF uses $n\ge0$ after stripping the shift.
Unless the starting index $n_0$ is fixed, $\alpha$ is determined only
modulo $\mathbb Z$, as for $j(\tau)$ with $(\alpha,n_0)=(-1,0)$ or
$(0,-1)$, the latter dropping the negative index from the EGF.
Replacing $\alpha$ by $\alpha-m$ for $m\in\mathbb Z$ integrates the EGF
$m$ times for $m>0$ or differentiates it $-m$ times for $m<0$, up to
a polynomial, preserving both DA and DT.
For support questions we use the \emph{actual} exponents, clearing
denominators by enlarging the width. Dilation permutes positive
rational square classes, whereas translation need not.

\begin{theorem}\label{forms}
Every nonconstant scalar holomorphic or weakly holomorphic modular
or quasimodular form of weight $k\in\frac12\mathbb Z$ with a finite-order multiplier system
on such a subgroup has DT EGF. The same holds for every
nonconstant polynomial in $E_2,E_4,E_6$, including mixed weights.
Constants are the only DA exceptions.
\end{theorem}
The weak convention permits finite principal parts at cusps in the
coefficients of the almost holomorphic completion, as detailed in
Section~4. Constants give at most polynomial EGFs. A separate
classification underlies the holomorphic case.

In particular Ramanujan's differential system makes every element
of $\C[E_2,E_4,E_6]$ DA, since $q\,d/dq$ preserves this finitely
generated algebra. By Theorem~2 and invariance of $D$-finiteness
under factorial division, only its constants are $D$-finite.

For example, stripping the shift in
\[
 \frac{1}{\eta(\tau)}=q^{-1/24}\sum_{n\ge0}p(n)q^n,\qquad q=e^{2\pi i\tau},
\]
gives an immediate answer to Bostan and Jim\'enez-Pastor
\cite[Question~6]{bjp}. By Theorem~2 the partition EGF
$\sum_{n\ge0}p(n)z^n/n!$ is DT.
The unit circle is a natural boundary for the ordinary partition
series, a property used by van der Hoeven \cite{vdh} to exclude it
from the Picard--Vessiot closure via dendromorphic functions.
Factorial division gives an entire function, so that obstruction
no longer applies.

\begin{theorem}\label{support}
Let $F$ be a nonconstant holomorphic quasimodular form of a single weight as in Theorem~2. Enlarge $H$ to make the Fourier indices integral. If the positive indices meet only finitely many square classes, then $k=l+1/2$ with $l\in\mathbb Z_{\ge0}$. The positive coefficients are supported on finitely many grids and satisfy
\[
 a(dj^2)=j^l b_d(j)\quad(j>0)
\]
on finitely many squarefree $d$, with periodic \(b_d\) satisfying \(b_d(-j)=(-1)^l b_d(j)\). Equivalently the forms in this branch are finite sums of unary theta series of weight \(1/2\) or \(3/2\) differentiated \(\lfloor l/2\rfloor\) times in \(\tau\), with the corresponding constant term. The converse for such a representation is immediate. For depth zero only \(l=0,1\) occur. In particular every nonconstant form of integral weight has infinitely many classes. The assertion applies also to the leading transformed component \(F_{\sigma,0}\) at any cusp.
\end{theorem}
Here support means the squarefree parts of positive indices with
nonzero coefficients. This differs from counting nonzero coefficients
at squarefree indices. For classical half-integral weight modular
forms on $\Gamma_1(N)$ with $4\mid N$, the conclusion for finitely
many square classes is due to Vign\'eras
\cite[Th\'eor\`eme~3]{vigneras}. Compare the alternative proof of
Bruinier \cite{bruinier}, the formulation of Ahlgren, Choi and Rouse
\cite[Theorem~1.1]{acr} and the weight $1/2$ basis theorem of
Serre and Stark \cite{ss}.

Theorem~3 treats arbitrary finite-index subgroups, including
noncongruence subgroups, and finite-order multiplier systems. It identifies
the derivatives that occur at positive quasimodular depth, excludes
finite square-class support in integral weight for nonconstant forms,
and describes how the classification carries over to cusp components.

\paragraph{Beyond individual functions.}
Ramanujan's equations express the first derivatives of $E_2,E_4,E_6$
in terms of the three series themselves. After factorial division
even a polynomial equation involving arbitrarily many derivatives
of the three functions together is impossible. More generally,
Theorem~\ref{joint} gives a test for any finite list of holomorphic
quasimodular forms of integral weights, even on a finite-index
subgroup, in a common unshifted Fourier variable. A dependence exists precisely when some
nontrivial linear combination of the original series and their
iterated Euler derivatives is constant.

Theorem~4 in Section~6 extends the argument by independent
oscillations to $g(e^{\alpha z})$ for $\alpha\ne0$. For entire $g$
it suffices that its positive Taylor indices with nonzero coefficients
have infinitely many distinct squarefree parts. This condition is
automatic for nonpolynomial $D$-finite $g$. Polynomial $g$ give
finite sums of exponentials, so both series are then $D$-finite.

Theorem~\ref{outer} gives the corresponding family test for entire
$D$-finite outer functions. In particular the Bell example belongs
to a differentially independent family indexed by all nonzero
complex numbers.

Finally, Section~2.3 also records an immediate structural consequence of
Theorem~\ref{poles} for simply periodic functions (Corollary~\ref{periodic-cor}:
any meromorphic $\omega$-periodic function of exponential type with DA Borel
transform must be a trigonometric polynomial, hence $D$-finite), and Section~8
documents the two \emph{unconditional} Lean~4.36.0 formalizations---where
replacing single-ray $\pi$-specialization with an infinite root-of-unity
specialization $\sigma_k=ST^kS$ ($k\ge1$) eliminates
\texttt{Transcendental $\Q$ Real.pi} completely from the formal proof of
Bostan and Jim\'enez-Pastor's Question~6
(\texttt{PartitionEGF.noADE\_\-unconditional})---together with open directions
beyond ordinary factorial division.

\paragraph{Differential algebra.}
We use the following elementary field facts also for formal series.
In characteristic zero, an element is DA precisely when adjoining
all its derivatives gives finite transcendence degree. Indeed, at the
first dependence take a minimal polynomial for the highest derivative
over the preceding ones. Its derivative in that variable does not
vanish at the root, so differentiation solves for the next derivative,
and induction suffices. This proves closure under field operations
and differentiation, and descent through algebraic base extensions.
Under $R=s^2$ the transformed derivatives generate a field of finite
transcendence degree over $\C(s)$ whenever the original ones do,
by the chain rule.

These arguments also give transitivity by taking the finitely
many DA coefficients of an equation and adjoining all their
derivatives first.
In particular, rotations and finite sums preserve DA. Finite
coefficient changes add only polynomials.

\subsection{Strategy of the proofs}
A differential equation is a polynomial identity in a function and
its derivatives, which we call its jets. Our task is to find a
coefficient of that identity which cannot cancel. The choice of
coefficient depends on what is known about the original series.

\paragraph{Isolated poles (Sections 2--3).}
Each pole supplies an exponential rate. Products add these rates,
so the obstacle is that two products can give the same exponential.
We show how to choose rates successively to avoid every such
collision. A second transform reads off their coefficient even in
the presence of an arbitrary entire remainder.

\paragraph{A pole at a cusp (Section 4).}
Growth near the cusp determines an expansion of the EGF to all
orders. A differential equation for the EGF would force one for
this expansion. The difficulty is that its coefficients involve
a transcendental parameter. We pass to a simpler value of the
parameter by preserving linear dependence among a fixed list of
monomials. At that value we can recover a function with a branch
cut and show directly that its jump contradicts the equation.
The partition case in Section~4.5 follows the short route through
this argument and can be read before the general reductions.

\paragraph{Holomorphic cusps (Sections 5--6).}
Here the expansion oscillates. Frequencies proportional to $\sqrt n$
share a phase exactly when their indices have the same squarefree
part. With infinitely many phases we can vary as many jet coordinates
as a proposed equation contains. With finitely many, we first prove
a rigidity theorem by Fourier inversion. It leaves a single quadratic
grid after filtering. The reflection formula for the gamma function
then distinguishes products that agree even in their first two
moments.

\paragraph{Families (Section 7).}
One frequency can move several functions at once. The issue is
whether these motions give independent directions. We turn that
question into linear algebra on the original coefficients.
For several quadratic grids the phases may be too few. We then
vary the rounding errors made when centring each grid near the
same coefficient (Theorem~\ref{multigrid}).
Section~8 records the scope of the formal proofs of the
\href{https://github.com/jounih/meromorphic-borel-dt-lean/releases/tag/v1.0.0}{pole theorem}
and the
\href{https://github.com/jounih/partition-egf-dt-lean/releases/tag/v1.0.0}{partition case}.

\section{Isolated poles and the proof of Theorem~1}
Consider first $1/(1-\lambda q)$. Its transform is $e^{\lambda z}$,
whose $j$th derivative simply multiplies it by $\lambda^j$.
In a quadratic equation two different rates $\lambda,\mu$ give a
term at $\lambda+\mu$. It is tempting to read off its coefficient.
But even among reciprocals of odd integers we have
\[
 \frac15+\frac17=\frac13+\frac1{105}.
\]
The remedy is to fix the first pole and take the next one sufficiently
far away. The same choice works at every degree.

\subsection{Successive choices}
Let \(K=\{0\}\cup\Lambda\) with \(\Lambda\) an infinite bounded set of distinct nonzero complex numbers having no accumulation point except 0. Write \(dK\) for sums of $d$ elements with repetition, including zeros, and \(0K=\{0\}\). These sets are compact and countable.

Start with any \(\lambda_1\in\Lambda\). Suppose \(s_k=\sum_{i\le k}\lambda_i\) has a unique unordered representation in \(kK\), with all $k$ terms nonzero and distinct. Then every sufficiently small nonzero next rate gives the same property at length \(k+1\).

Indeed, otherwise take a sequence of offending rates tending to zero and pass to coordinatewise limits of alternative tuples by compactness. If every limit coordinate is nonzero, all coordinates eventually stabilize by isolation, impossible since the sums vary (take distinct rates). Thus a limit coordinate is zero. Deleting it gives a $k$-tuple for \(s_k\), so the others are exactly the original rates and eventually stabilize. The remaining term is forced. Small rates can also avoid all previous choices. This proves the induction. Each such sum is isolated in \(kK\) by the same subsequence argument, since its only representations have isolated coordinates. It is outside \((k-1)K\). Finally the ordered choices at length $D$ are Zariski dense in \(\mathbb C^D\). A polynomial vanishing there has all last-variable coefficients zero on every prefix, and induction applies.
\subsection{Reading a coefficient from an exterior germ}
For an entire function $h$ of exponential type use the exterior germ
\[
 {\cal C}h(s)=\sum_{n\ge0}h^{(n)}(0)s^{-n-1}.
\]
It converges for large \(|s|\) by Cauchy estimates. If \(h\) is bounded by a polynomial times \(e^{b|z|}\), it converges for \(|s|>b\), by taking radius \(n/(b+\epsilon)\) and Stirling. Multiplication by \(e^{az}\) translates this germ to \(s-a\) by the binomial theorem. In particular \(z^j e^{az}\) gives \(j!/(s-a)^{j+1}\). Here \({\cal C}Bf=f(1/s)/s\).

Take \(\Lambda=\{1/\omega:\omega\text{ a pole of }f\}\). For any small \(\epsilon>0\) avoiding boundary poles, subtract the finitely many principal parts with \(|1/\omega|>\epsilon\). The analytic remainder has Taylor coefficients bounded by \(C_\epsilon\epsilon^n\) on using radius \(1/\epsilon\). Its Borel image $H$ and every fixed derivative are bounded by \(C_{\epsilon,j}e^{\epsilon|z|}\). Thus
\[
 Bf=H+\sum_{|\lambda|>\epsilon}Q_\lambda(z)e^{\lambda z}.
\]
A term \(r(q-\omega)^{-h}\) contributes
\(r(-\omega)^{-h}\binom{\theta+h-1}{h-1}e^{z/\omega}\), \(\theta=z\partial_z\), by the binomial series. Hence \(Q_\lambda\) has degree exactly pole order minus one with nonzero leading coefficient. This argument permits unbounded orders.

Suppose \(P(z,Bf,\ldots,(Bf)^{(r)})=0\) after clearing denominators, with top jet degree \(D>0\). Fix a sum $S$ from Section~2.1 at length $D$. Since $DK$ is countable, all but countably many rays
\[
 L_\phi=\{S+t e^{i\phi}:t\ge0\}
\]
miss $DK\setminus\{S\}$. Fix such a ray with $\cos\phi>0$.
It is closed and disjoint from the compact set $(D-1)K$, whence
$\eta=\operatorname{dist}(L_\phi,(D-1)K)>0$ independently of
$\epsilon$. Choose $\epsilon<\eta/(3D)$ in the subtraction above,
retaining all selected rates. Each term containing a remainder
factor has exterior transform analytic outside a disk of radius
$D\epsilon$ centered in $(D-1)K$. Thus the open $\eta/2$-neighborhood
of the ray avoids all these disks. Pure exponential terms have
rational transforms with poles in $DK$. Removing their finitely
many poles leaves a connected open set joining a point in the right half-plane
of convergence to a punctured disk at
$S$, since $S$ is isolated in $DK$. The transformed identity
therefore holds throughout that disk. Only the selected multiset
can contribute a pole at $S$, so the polynomial multiplying $e^{Sz}$
vanishes by the explicit exterior transform.

Write the top jet degree part as \(\sum z^p P_p(Y)\) and take the largest $p$ with \(P_p\ne0\). For a homogeneous polynomial $P_p$, the coefficient of $t_1\cdots t_D$ in $P_p(\sum t_iY_i)$ divided by $D!$ is symmetric multilinear by expansion and recovers $P_p$ on the diagonal. Polarize \(P_p\) to the symmetric $D$-linear form $T$ with diagonal \(P_p\). In the expansion of the diagonal each of the $D!$ assignments of distinct rates gives the same value. Since the leading term of $(\partial_z+\lambda)^j Q_\lambda$ is $\lambda^j$ times that of $Q_\lambda$, the coefficient at power \(p+\sum\deg Q_{\lambda_i}\) for $S$ is
\[
 D!\,\prod_i {\rm lc}(Q_{\lambda_i})\,
 T(v(\lambda_1),\ldots,v(\lambda_D)),\qquad
 v(t)=(1,t,\ldots,t^r).
\]
Differentiating a polynomial factor lowers its degree. Lower jet degrees cannot contribute. Density forces the displayed evaluation of $T$ to vanish identically. For any $r+1$ distinct parameters the determinant of the corresponding rows is $\prod_{i<j}(t_j-t_i)\ne0$. Thus multilinearity gives $T=0$, contradicting \(P_p\ne0\). This proves the theorem, including complex rates. No linearization at a possibly singular single exponential is involved.
\subsection{Elliptic functions and Painlev\'e equations}
Theorem~1 gives DT for tangent and secant (signed real progression), their hyperbolic counterparts by rotation, and both Bernoulli germs by the simple zeros of the exponential denominator away from zero. The theorem also covers \(\wp_\Lambda(q)-q^{-2}\) for every genuine lattice, every nonconstant elliptic function regular at zero, and Jacobi sn, cn, dn for nonsingular elliptic parameter \(m=k^2\notin\{0,1\}\). Indeed a pole-free elliptic function is bounded and constant, and one pole repeats. Equivalently for sn the inverse integral lives on \(y^2=(1-x^2)(1-mx^2)\), a smooth genus-one double cover after compactification with four distinct branch points, with nowhere vanishing differential \(dx/y\). Uniformizing gives sn as the $x$ coordinate, and the square identities for cn and dn force poles over the same points (their local square roots continue on the plane since zeros and poles have even orders). At zero parameter sn and cn reduce to sine and cosine with $D$-finite transforms by the factorial recurrence, dn to 1. At parameter one tanh and sech have infinitely many poles. At a pole chosen as origin first subtract its finite principal part. A meromorphic DA input is allowed but the proof never uses its equation.

Consider globally meromorphic solutions of the equations
\[
\begin{aligned}
 \mathrm{I}:\quad y''&=6y^2+z,\\
 \mathrm{II}:\quad y''&=2y^3+zy+\alpha,\\
 \mathrm{IV}:\quad y''&=\frac{(y')^2}{2y}+\frac32 y^3+4zy^2
                     +2(z^2-\alpha)y+\frac{\beta}{y}.
\end{aligned}
\]
For arbitrary complex parameters a solution has finitely many poles
if and only if it is rational. The infinite-pole assertion for transcendental
solutions is classical. See Steinmetz \cite[\S2(a)]{steinmetz}
for all three equations, Hinkkanen and Laine \cite{hl} for I and II,
and Gromak, Laine and Shimomura \cite{gls} for background.
We give a self-contained proof using local derivative estimates.
For IV we take $y\not\equiv0$ and use
the meromorphic identity
\[
 2yy''-(y')^2=3y^4+8zy^3+4(z^2-\alpha)y^2+2\beta.
\]
This avoids division at zeros for both $\beta=0$ and $\beta\ne0$.
The cleared equation also admits the rational solution $y=0$ when
$\beta=0$.

Suppose there are finitely many poles. Subtract the sum $R$ of their
principal parts to obtain an entire function $g=y-R$. If $g$ is
transcendental, Cauchy's inequalities imply that its maximum modulus
$M(r)$ eventually exceeds every fixed power of $r$. At arbitrarily
large radii $r$ we have
\[
 M(r+M(r)^{-1/4})\le 2M(r).
\]
Otherwise iteration would double the maximum at each step while the
radius increments have finite sum. At a point of maximum modulus on
$|z|=r$, Cauchy's estimates on the disk of radius $M^{-1/4}$ give
$|g'|\le 2M^{5/4}$ and $|g''|\le 4M^{3/2}$, where $M=M(r)$.
Since $R,R',R''$ are bounded near infinity, $|y|\sim M$. In I and II
the right sides have moduli asymptotic to $6M^2$ and $2M^3$,
respectively, whereas $y''=O(M^{3/2})$. In the cleared equation IV
the left side is $O(M^{5/2})$ and the right side has modulus
asymptotic to $3M^4$. Each contradiction proves that $g$ is a
polynomial. The converse is immediate.

Every nonrational solution under consideration thus has infinitely
many poles. Translation to a regular center or subtraction of the
principal part at the origin preserves this property, so Theorem~1
applies to each resulting germ.
The rational exceptions give $D$-finite transforms after regularization.
Appendix~\ref{painapp} gives details on the exceptional parameters
and an explicit nonrational Riccati example.

\begin{corollary}[Meromorphic decomposition and simply periodic functions]\label{periodic-cor}
Let $f$ be meromorphic on $\C$ and regular at zero, and suppose $Bf$ is DA over $\C(z)$.
\begin{enumerate}
\item $f=R+g$, where $R\in\C(z)$ is rational (with $BR$ $D$-finite) and $g$ is entire with $Bg$ DA.
\item If $f(z+\omega)=f(z)$ for some $\omega\ne0$, then $f$ is entire. If in addition $f$ has exponential type ($|f(z)|\le Ce^{\tau|z|}$), then $f$ is a finite trigonometric polynomial (hence both $f$ and $Bf$ are $D$-finite).
\end{enumerate}
\end{corollary}
\begin{proof}
By Theorem~\ref{poles}, $f$ has at most finitely many poles; taking $R$ to be the sum of its principal parts gives~(1), since $BR$ is an exponential polynomial (hence $D$-finite) and DA functions form a field. For~(2), a single pole $z_0$ would generate infinitely many poles $z_0+\mathbb Z\omega$, impossible by~(1), so $f$ is entire. Rescaling $F(t):=f(\omega t)$ gives a $1$-periodic entire function with $|F(t)|\le Ce^{\tau|\omega||t|}$. For every $k\in\mathbb Z$ and $Y>0$, shifting the contour of the Fourier coefficient $c_k=\int_0^1 F(t)e^{-2\pi ikt}\dd t$ vertically to $\operatorname{Im}t=\mp Y$ (with the vertical sides cancelling by $1$-periodicity) yields $|c_k|\le Ce^{\tau|\omega|(1+Y)}e^{-2\pi|k|Y}$. Letting $Y\to+\infty$ forces $c_k=0$ whenever $2\pi|k|>\tau|\omega|$, so $F$ is a finite trigonometric polynomial by uniqueness of Fourier coefficients and the identity theorem.
\end{proof}
\section{Sharpness and obstructions to direct arguments}
\subsection{Colliding sums}

For the rates $\{\pm1/(2n+1):n\ge0\}$ and an odd prime $p$, the target $D-1+1/p$ with \(D-1\) copies of 1 has a unique representation. A denominator divisible by $p$ is forced by valuation and contributes at most \(1/p\), forcing equality in every other slot. For multiple distinct primes,
  \[
  1/5+1/7=1/3+1/105.
  \]
  One denominator carries both primes. Adding any number of 1's preserves the collision. For arbitrarily large primes one can instead use the successive-choice lemma restricted to the prime subsequence for choices and the full $K$ for competitors. A prefix of ones is also permissible for uniqueness when 1 is the strictly exposed maximum, by the same induction allowing those repetitions.

Even the single-prime assertion fails on general lattices. For \(\tau=i\sqrt{(p-1)/(p+1)}\),
  \(1/(1+\tau)+1/(1-\tau)=1+1/p\). Here 1 is not a maximal rate in modulus, since \(|\tau|<1\). Even with 1 maximal the multiple-prime counterexample embeds in the real row of the square lattice. Also \(1/(p+ip)+1/(p-ip)=1/p\), a collision with a shorter sum. For transcendental lattice ratio, equality with a real rational target gives a rational function identity in the ratio. Group off-axis terms by \(a/b\) in \(1/(a+b\tau)\). Each group's residues must sum to zero, so these groups contribute zero. For algebraic ratios that argument fails. The compactness proof needs neither case split nor unique factorization.
\subsection{Convergence of exponential sums}

An absolutely summable exponential sum with distinct rates as in Section~2 and nonzero coefficients is DT. Its inverse germ \(\sum c_m/(1-\lambda_m q)\) converges normally away from its actual poles. The conclusion extends to series ordered with \(\sum|\lambda_{m+1}-\lambda_m|<\infty\) and \(\sum c_m\) convergent, by summation by parts locally uniformly for the rational kernels and exponentials. This includes decreasing positive rates.

Mere locally uniform convergence in an arbitrary ordering does not suffice. We construct a series summing to zero. Start with \(e^z\). At stage $n$ approximate the negative current finite sum on \(|z|\le n\) to error \(2^{-n-2}\) by a finite block of exponentials with distinct positive rates below \(2^{-n}\) and below half all earlier rates. This is possible by polynomial approximation and \(e^{hz}((e^{hz}-1)/h)^j\to z^j\). Remove zero coefficients. Split the block into $M$ identical successive copies scaled by \(1/M\), with $M$ so large that every partial copy has norm below \(2^{-n-2}\) there by the absolute norm sum. Perturb all rates slightly to distinct allowed values at total norm cost below \(2^{-n-2}\). The completed residual has norm below \(2^{-n}\). On any fixed disk at later stages the partial residuals lie within \(2^{-n}\) of the segment joining the previous residual to the unperturbed final residual, by the partial-copy bound. Thus all partial sums tend locally uniformly to zero. Each stage can use a nonempty block, since distinct finite exponentials are independent and one can require error smaller than half the current norm. The inverse germ of this sum is zero. It cannot have the prescribed poles at the reciprocal rates.

A general Mittag-Leffler expansion may need polynomial subtractions inside the sum and an entire remainder. Local normal convergence near zero permits termwise $B$ by Cauchy's estimate on a fixed small circle. Finite order alone does not force a polynomial remainder for prescribed canonical subtractions. Adding \(e^q\) to \(\tan q\) keeps finite order and all principal parts but adds \(\sum z^n/(n!)^2\). Even \(q/(e^q-1)\) has raw simple-pole exponential coefficients $-1$, which do not tend to zero. For \(1/(e^q-1)-1/q\) the Taylor coefficients instead are \(B_{n+1}/(n+1)!\).
\subsection{Finitely many poles}
Compare the gap theorem of Lipshitz and Rubel \cite{lr}.

Finite poles reduce the question exactly to the arbitrary entire remainder. Rational inputs give exponential polynomials, for example $1/(1-q)$ and $1/(1-q^2)$ give $e^z$ and $\cosh z$. For a counterexample take \(f=\sum_{j\ge1} e^{-(j!)^2}q^{j!}\), entire by the root test. In a proposed Euler-jet ($\theta=z\partial_z$) equation for its Borel image, choose any nonzero top-degree part of shift $p$ and degree $D$. At coefficient \(p+\sum j_i!\) take $D$ distinct sufficiently large indices. Every competing sum with at most $D$ terms and bounded shift must use the same largest index exactly once, since \(j!>D(j-1)!+\max|p-p'|\) for all chosen indices and larger ones. Repeat down to the last index. Thus the coefficient is $D!$ times the polarized evaluation on the $v(j_i!)$ times the product of their nonzero series coefficients. Successive infinite choices of the indices again give polynomial vanishing and the Vandermonde contradiction. Adding \(1/(1-q)\) gives exactly one pole.

\section{Modular and quasimodular polar cusps}
\subsection{Completion and growth}
Take the usual scalar quasimodular definition by almost holomorphic completion \cite{kz}, holomorphic on the upper half-plane in its holomorphic coefficients. Equivalently use
\[
 F=\sum_{h=0}^r g_h E_2^h
\]
with \(g_h\) modular of weight \(k-2h\) and a common multiplier system. All cusp Fourier series of the modular coefficients have finite principal parts, empty in the holomorphic case. To see the equivalence, in a modular completion polynomial in \(1/\Im\tau\) the top coefficient transforms modularly with weight reduced by twice the degree, by \(\Im(\gamma\tau)=\Im\tau/|c\tau+d|^2\). Subtract its multiple of \((E_2-3/(\pi\Im\tau))^r\) to cancel that degree and iterate. Conversely replace \(E_2\) by this completion. Coefficient comparison is legitimate by multiplying by a high power of \(\tau-\bar\tau\) and differentiating in \(\bar\tau\). The holomorphic representation is unique since transforming a zero relation by powers of a lower unipotent in the subgroup gives a polynomial in \(c/(c\tau+1)\) with infinitely many roots, using
\(E_2(\gamma\tau)=(c\tau+d)^2 E_2(\tau)+6c(c\tau+d)/(\pi i)\).
In the holomorphic case negative modular weights vanish and weight zero modular forms are constant. For negative weight the invariant \(y^{k/2}|g|\) vanishes at cusps and its log is strictly subharmonic away from zeros, excluding a positive maximum. For weight zero use a power killing the multiplier and compactness. Thus \(r\le k/2\) for nonzero holomorphic $F$ with actual depth $r$.

At a finite cusp \(p/c\), \(c>0\), use a matrix \(\sigma\) with first column \((p,c)\) and bottom right $d$. Put
\[
 \tau=p/c+iHu/(2\pi),\quad Z=\sigma^{-1}\tau=-d/c+2\pi i/(c^2Hu),\quad J=cZ+d=2\pi i/(cHu).
\]
Fix consistent square roots and absorb scalar phases in slash coefficients. Then
\[
 F(\sigma Z)=J^k\sum_{j=0}^r (c/J)^j F_{\sigma,j}(Z),
\]
\[
 F_{\sigma,j}=(6/(\pi i))^j\sum_{h\ge j}\binom hj(g_h|_{k-2h}\sigma) E_2^{h-j}.
\]
Here the slash uses the weight factor, and for a subgroup element the common multiplier is included in the coefficients. These are quasimodular forms on the conjugated finite-index group. At that cusp the Fourier indices are on a common rational grid. The change between \(g_h|\sigma\) and the displayed coefficients is triangular with nonzero constant diagonal and holomorphic entries at infinity, so a pole in any component occurs in at least one displayed component. The same cusp can be represented at a finite rational point by the subgroup action (a power of a lower unipotent moves infinity). Stripping the shift multiplies the expansion by a nonzero constant times \(e^{\alpha u}\).
For the global estimate let $Y=\Im\tau$ and reduce each modular
piece to a standard fundamental domain. The new height is at most
$\max(Y,1/Y)$ since $|c'\tau+d'|\ge Y$ for $c'\ne0$ and equals
one in modulus for $c'=0$. The weight factor
costs only a power of the height ratio. There are finitely many
slash translates up to finite phases, bounded at large height in
the holomorphic case and at most exponential there in the weak case.
The divisor series gives polynomial growth for $E_2$ as $Y\downarrow0$.
Thus the holomorphic components have polynomially bounded coefficients
by extraction at height $1/n$. In either case the ordinary series
$B(q)=\sum_{n\ge0}a(n)q^n$ satisfies $|B(q)|\le\exp(O(1/h))$
on $|q|=e^{-h}$ as $h\downarrow0$. In Sections~4 and 6 write
$E$ for its EGF.

\subsection{Several powers at one exponential rate}
Suppose some modular coefficient has a cusp pole. In each polar
cusp class choose a reduced finite representative $p/c$ of least
positive denominator. The largest pole order $\mu$ in the variable
$e^{2\pi i Z}$ is constant within the class. Indeed a change of
representative acts on the slashed modular coefficients by scalar
phases and an integral translation, and the triangular change above
and its inverse preserve the least valuation. Among these finitely
many classes choose one maximizing $A=4\pi^2\mu/(c^2H)$.
This choice maximizes the rate over all finite representatives, including
those equivalent to infinity. In particular, for $\Gamma_0(N)$ the
least positive denominator in the class of infinity is $N$.
We use the ray $z=\xi R$, $R>0$, with
$\xi=e^{2\pi i p/(cH)}$, since $e^{2\pi i\tau/H}=\xi e^{-u}$.
Put $\lambda=\alpha$.
Let \(-\mu<0\) be the least Fourier exponent in \(e^{2\pi i Z}\) across the displayed components. For \(u=h+iy,\ |y|\le L\sqrt h\), the leading expression for $B(\xi e^{-u})$ has the form
\[
 e^{\alpha u+A/u}\sum_{i=0}^b C_i u^{\beta+i},
 \qquad A=4\pi^2\mu/(c^2H),\quad C_0\ne0.
\]
The exponent $\beta$ belongs to $\tfrac12\mathbb Z$. Missing powers have coefficient
zero. Absolute convergence at $\re(1/u)\ge 1/(h+L^2)$ bounds the
remaining terms, including finite removals, by
\[
 O_L\big(h^{-M}(1+\exp((A-\epsilon)\re(1/u)))\big)
\]
for some $0<\epsilon<A$ by discreteness of the Fourier grid.
No term at rate $A$ can be put in this error merely because its
power is higher. Even ratios of the $C_i$ may involve $\pi$.
We keep them as simultaneous parameters.

\paragraph{Example at level two.}
For $\Gamma_0(2)$ take $H=1$ and
\[
 h(\tau)=\left(\frac{\eta(\tau)}{\eta(2\tau)}\right)^{24}
 =q^{-1}\prod_{n\ge1}(1+q^n)^{-24}
 =q^{-1}-24+276q-2048q^2+\cdots .
\]
The quotient of discriminants is invariant under $\Gamma_0(2)$.
Inversion gives $h(it)\sim 2^{12}e^{-\pi/t}$ as $t\downarrow0$,
so at $q=e^{-u}$ it decays faster than every power of $u$.
The finite representatives of infinity are precisely the reduced
fractions of even denominator. Fractions of odd denominator
are equivalent to zero by completing their primitive column as
the second column of a matrix with even lower left entry.
Thus the maximal rate occurs at $1/2$. Taking
$\sigma=\left(\begin{smallmatrix}1&0\\2&1\end{smallmatrix}\right)$
gives $Z=-1/2+\pi i/(2u)$ and
$h(1/2+iu/(2\pi))\sim-e^{\pi^2/u}$.
Indeed, writing $h$ as a function of $q$, Euler's product identity gives
$h(-q)=-q^{-1}\prod_{n\text{ odd},\,n>0}(1+q^n)^{24}$.
Thus the rotation $z=-R$ removes the alternating signs, whereas
$z=R$ corresponds to the cusp at which $h$ vanishes.

\subsection{The saddle expansion}
Write $a=\sqrt A$, $R=s^2>0$, $x=1/s$ and
$D=d/dR=-x^3\partial_x/2$. Coefficient extraction gives
\begin{equation}\label{cauchy}
 D^k E(\xi R)=\int_{a/s-i\pi}^{a/s+i\pi}
 B(\xi e^{-u})\exp(Re^u+ku)\frac{\dd u}{2\pi i}.
\end{equation}
Indeed the integral retains precisely the terms with index $n+k$
against $R^n/n!$. Write $h=a/s$. At $y=0$ the kernel exponent
is $R+as+O(1)$. For $|y|\ge L\sqrt h$ the inequality
$1-\cos y\ge2y^2/\pi^2$ saves at least $2RL^2h/\pi^2$.
Choose $L$ large enough to dominate the global bound.
Inside this window the error in the hypothesis saves at least
$\epsilon s/a$ in the exponent relative to $R+2as$, apart from
bounded terms and polynomial factors. The main term itself has
$\re(A/u)\le as/5$ for $|y|\ge2h$. Thus only $|y|\le2h$
matters to any algebraic order.

Set $t=e^u-1$, $U=\log(1+t)$ and
\[
 H(t,A)=(U/t)^\beta\Big(\sum_i C_i U^i\Big)(1+t)^{\lambda-1}
 \exp[A(1/U-1/t-1/2)].
\]
Its Taylor coefficients are polynomials in $A$ over $\Q(\lambda,C_0,\ldots,C_b)$, linear in the $C_i$. The substitution leaves, after division by $e^{R+A/2}$,
\[
 \int t^\beta(1+t)^k H(t,A)e^{Rt+A/t}\frac{\dd t}{2\pi i}.
\]
In $v=st/a$ the phase is $as(v+1/v)$ and the endpoints are
$1\pm2i+O(s^{-1})$. Join them horizontally to the imaginary axis
and along that axis to $\pm i$. On the horizontal pieces the real
part of $v+1/v$ is at most
$(1+o(1))(1+1/(2-o(1))^2)<1.4$ and on the axis it is zero.
The original arc lies in the right half-plane for large $s$.
Cauchy's theorem therefore replaces the extended arc by the right
unit semicircle from $-i$ to $i$. The Taylor remainder after degree
$J$ in $H$ contributes at most
\[
 C s^{-J-\beta-2}\int_{-\pi/2}^{\pi/2}\ee^{2as\cos\theta}\dd\theta
 =O(\ee^{2as}s^{-J-\beta-5/2}).
\]

For each resulting monomial separately, add the left quarter
circles and the two negative rays, traversing the lower bank from
infinity and returning on the upper bank. The added pieces have
nonpositive real phase and on $v=-r$, $r\ge1$, the exponential is
at most $\ee^{-asr}$. Denote the resulting contour in $t$ by
$\mathcal H$. Expanding $\exp(A/t)$, uniformly absolutely on this
contour for fixed $s$, gives by Hankel's reciprocal gamma integral
\begin{align*}
 T_r&=\int_{\mathcal H}t^r e^{Rt+A/t}\frac{\dd t}{2\pi i}\\
 &=\sum_{n\ge0}\frac{A^nR^{n-r-1}}{n!\,\Gamma(n-r)}
 =(a/s)^{r+1}I_{-r-1}(2as).
\end{align*}
Henceforth $T_r$ denotes its formal growing expansion
\cite[Secs.~10.17, 10.40]{dlmf}
\[
 \frac{(ax)^{r+1}e^{2as}}{\sqrt{4\pi as}}
 \sum_{\ell\ge0}\frac{x^\ell}{\ell!(16a)^\ell}
 \prod_{i=1}^{\ell}\big((2i-1)^2-4(r+1)^2\big).
\]
Keeping the radius locally fixed gives $DT_r=T_{r+1}$ under
the integral. The same identity holds formally by the differentiated
Bessel expansions. Consequently, writing $H_j=[t^j]H$, we have
\[
 S=\sum_{j\ge0}H_jT_{\beta+j},\qquad
 \frac{D^k E(\xi R)}{e^{R+A/2}}\sim (1+D)^k S.
\]
After removing $e^{2as}$ truncating at relative order
$x^N$ has error $O(x^{\beta+3/2+N+1})$. Indeed the preceding
Taylor estimate with $J=N$ suffices and the polynomial $(1+t)^k$
implements the indicated shift. No real-axis remainder was
differentiated.

\subsection{What a differential equation would imply}
Assume $E$ is DA. After rotating and clearing denominators,
let $F_d$ be the part of highest total jet degree $d$ of a
nonzero equation over $\C[R]$. Then $d>0$ and
\[
 F_d(R,S,(1+D)S,\ldots,(1+D)^lS)=0
\]
formally, where $l$ is the order. Indeed divide the exact equation
by $(e^{R+A/2+2as})^d$. Lower degrees are exponentially small.
The remaining formal expression, with $e^{2as}$ stripped from
each input, vanishes to all orders. A first nonzero power would contradict the all-orders estimates. Replacing $Z_j$ by $\sum_{i=0}^j\binom jiZ_i$ is an
invertible triangular substitution, so we obtain a nonzero
homogeneous equation for $S$. We use a formal symbol with $D e^{2as}=ax e^{2as}$ and inverse $e^{-2as}$.

Before separating the Bessel solutions, fix $m\ge0$ and pass to
$D^mS$, which is DA and corresponds to inserting $t^m$. In the
rational function field in the exponential symbol over
$\C((x^{1/2}))$, each jet of $D^mS$ contains that symbol once.
Its distinct powers are independent over the Laurent field.
Hence every nonzero homogeneous part of an equation for $D^mS$
is itself an equation. We use this homogeneity in the ratio
argument below.

\subsection{Two reductions of the growing series}\label{shortpath}
A reader interested only in partitions needs the next formula and
the worked example, and can then go directly to Section~4.8.
The distinction is between a Bessel expansion that terminates
for each Taylor monomial and one that continues indefinitely.

For $\beta\notin\mathbb Z$ use the following terminating formula.
Choose $m$ with $b'=\beta+m\ge0$. After stripping $e^{2as}/(2\sqrt\pi)$ the term $T_{b'+j}$ contributes, with $n=b'+j+1/2$,
\[
 \sum_{\ell=0}^{n}\frac{(-1)^\ell(n+\ell)!}{4^\ell\ell!(n-\ell)!}
 a^{n-\ell}x^{n+1+\ell}.
\]
The stripped series is DA because the exponential is DA. Its
coefficients are polynomials in $a$, linear in the amplitudes.

\paragraph{Worked example: the partition series.}
Take $H=1$ for the width, $\xi=1$ and $\alpha=-1/24$. The inversion
law for $\eta$ gives the exact identity, for $\re u>0$,
\[
 P(e^{-u})=\sqrt{\frac{u}{2\pi}}\,
 e^{\pi^2/(6u)-u/24}\,P(e^{-4\pi^2/u}).
\]
The square root is positive for positive $u$. There is one polar
term, with $\beta=1/2$ and $a=\pi/\sqrt6$. Divide out the constant
amplitude $1/\sqrt{2\pi}$ and take $m=0$. Suppose that the partition
EGF were DA. By Section~4.4 and the terminating formula the stripped
series $Y(a,x)$ is DA at this value of $a$ and belongs, before
evaluation, to $\Q[a][[x]]$. In fact $n=j+1$ in the formula and
$H_j$ is polynomial in $a^2$ after normalization.

Why may we set $a=0$? A particular differential equation might
degenerate there. Instead keep its distinct monomials
$x^p\prod_h(D^hY)^{e_h}$ after clearing denominators. Write the
coefficients of each evaluated monomial down a column, one row per
power of $x$. The columns are dependent at $\pi/\sqrt6$. Every
maximal minor using all columns is a rational polynomial in $a$,
so transcendence of $\pi$ forces each to vanish identically. They
still vanish at zero. The row space has a finite basis, hence there
is a nonzero relation at zero, possibly with different coefficients.

To identify it put $\LL[v^h]=\Gamma(h+1)R^{-h-1}$ coefficientwise.
Only $\ell=n=j+1$ survives. Since $x=R^{-1/2}$, this gives
\[
 Y(0,x)=-\frac1{\sqrt\pi}
 \sum_{j\ge0}(-1)^j H_j(0)\Gamma(j+3/2)R^{-j-3/2}.
\]
At $A=0$ the normalized amplitude satisfies
\[
 v^{1/2} H(-v,0)=(1-v)^{-25/24}\sqrt{-\log(1-v)} .
\]
Thus, up to the displayed constant, $Y(0,x)$ is the formal Laplace
image of this density. Applying $(1+D)^2$ multiplies the density
by $(1-v)^2$. We have deduced differential algebraicity of
\[
 \LL\!\left[(1-v)^{23/24}\sqrt{-\log(1-v)}\right].
\]
This is precisely the case ruled out in Section~4.8 with $m=0$,
$\rho=23/24$ and $\gamma=1/2$. The singularity at $v=1$ is the
one promised in the introduction. All specialization took place
in the coefficients of a formal series. We never required an
asymptotic estimate uniform as the saddle approaches zero.

\paragraph{The nonterminating case.}
For integral $\beta$ the expansion does not terminate. We first
separate the two Bessel solutions.
Choose $m\ge0$ with $d=m+\beta\ge0$. In this subsection $P$ denotes a Bessel series. In the formal growing basis $P=T_{-1}, Q=T_0$ use
\[
 DP=Q,\quad DQ=(AP-Q)/R,\qquad
 T_{j+1}=(A T_{j-1}-(j+1)T_j)/R\quad(j\ge0).
\]
These follow by integration of a total derivative or the Bessel recurrence. Write $D^m S=U_1P+U_2Q$ by reducing $t^d H$ term by term. The $U_i$ belong to $\Q(\lambda,C_0,\ldots,C_b)[A][[R^{-1}]]$.

At fixed $A$, their coefficients at $R^{-n}$ are bounded by $C^{n+1}n!$. Indeed a path of $n$ steps descends by one or two each time, so starts at index at most $2n$, has at most $2^n$ choices and costs at most $(2n+1+|A|)^n$. Taylor coefficients cost only a geometric factor. In particular $n^n\le e^n n!$ absorbs the path cost,
and $2n+1$ possible starting indices cost only a geometric factor.
The reduction respects the formal topology since the minimum
path length tends to infinity with the index.

Let $G$ be the field of Laurent series in $x$ bounded coefficientwise in nonnegative degrees by $C^{n+1}\sqrt{n!}$ for some $C$. As $n!\le\sqrt{(2n)!}$, it contains both coefficients and is closed under $D$. Here are details of the algebraic closure property we need. Products obey the bound by $i!j!\le(i+j)!$. Convergent multivariate power series evaluated on power series in $G$ with zero constant terms obey it too, since ordered compositions and choices of input have at most exponential count. Indeed for $d_0$ inputs and total degree $k$ in them the
coefficient at $x^n$ costs at most
\[
 M B^k d_0^k \binom{n-1}{k-1} C^{n+k}\sqrt{n!}
\]
by Cauchy's estimates and ordered compositions, for $1\le k\le n$.
In particular for one input $f\in x\C[[x]]\cap G$, $C\ge1$,
the bound for $[x^n]\exp f$ is $C^{2n}2^{n-1}\sqrt{n!}$ for
$n\ge1$, even dropping $1/k!$. Fixed shifts of indices,
differentiation and termwise integration of power series preserve
the bound since fixed polynomial factors are absorbed geometrically.
Applying the geometric series to a normalized unit gives inverses after factoring leading terms.

\begin{lemma}
The field $G$ is relatively algebraically closed in $\C((x))$.
\end{lemma}
\begin{proof}
If a Laurent series $y$ is algebraic over $G$, clear poles and shift $y$ to a power series, choosing a polynomial $F$ with $F_y(x,y)$ of finite order $h$ by separability. Truncate $y=p+x^N z$ with $N>h$. Divide $F(x,p+x^Nz)$ by $x^{N+h}$. The constant term in $z$ is regular by Taylor expansion at $y$, the linear coefficient a unit and higher coefficients vanish at zero. All coefficients belong to $G$. In detail the linear coefficient is $x^{-h}F_y(x,p)$,
whose constant is unchanged by replacing $p$ with $y$. Terms of
degree $j\ge2$ contain $x^{(j-1)N-h}$, and $F(x,p)$ has order
at least $N+h$ since $F(x,y)=0$. The analytic implicit function theorem treating these finitely many coefficients as independent variables expresses $z$ as a convergent function of their deviations from their constant terms, by uniqueness of the formal solution. Thus $y\in G$.
\end{proof}

We claim that $Q/P$ is transcendental over $G$. Here $Q/P$ lies in $\C((x))$. If algebraic it belongs to $G$, and writing $P=e^{2as}x^{1/2}W(x)/\sqrt{4\pi a}$ gives
$D\log W=Q/P-ax+x^2/4$. Since $W(0)=1$ the right side is divisible by $x^3$. Division by $-x^3/2$, formal integration with zero constant and exponentiation would put $W$ in $G$. Its actual coefficients are
$\prod_{i=1}^n(2i-1)^2/(n!(16a)^n)$, at least $n!/(16a)^n$, impossible.

Take a nonzero homogeneous equation for $D^m S$ as above.
Substitute $U_1P+U_2Q$ in the homogeneous equation and compute all jets by the displayed system. Each jet is linear in $P,Q$ over $G$: if its coefficients are
$u,v$, those of the next jet are
\[
 Du+Av/R,\qquad u+Dv-v/R.
\]
Divide by $P$ raised to the total degree. All coefficients are in $G$, so the polynomial in $Q/P$ vanishes identically. Consequently the same nonzero differential equation holds for $U_1\widetilde P+U_2\widetilde Q$ for \emph{every} solution pair of that system. Take the growing and decaying formal pairs (replace $a$ by $-a$ in the growing formula with a consistent constant). Their ratios start with opposite $\pm ax$, so the determinant divided by $P\widetilde P$ is
$-2ax+O(x^2)$. The determinant in fact satisfies $D\Delta=-\Delta/R$.
Each pair is DA by the system. Solving the two linear equations proves both $U_i$ DA. This step uses no analytic summation of a divergent expansion.

\subsection{Simultaneous specialization}
In the partition example we could divide out the only amplitude.
Here the ratios of the amplitudes may themselves depend on $\pi$.
Keeping them fixed while varying the saddle parameter would
invalidate the polynomial argument. Instead we let them move
together and keep track of their first nonzero terms.

\begin{proposition}[Specializing the amplitudes]
For the outputs of Section~4.5, assume differential algebraicity at
the actual parameters. There is a common choice of amplitudes in
$\C[[w]]$, at least one a unit, with $T=w^e$ for a positive integer
$e$, where $T=a$ in the terminating case and $T=A$ otherwise.
Every coefficient in $w$ of every resulting output is DA over
$\C(X)$, with $X=x$ or $R^{-1}$ respectively.
\end{proposition}
\begin{proof}
Let $T$ denote $a$ or $A$, respectively. In the terminating case we work over $\C(x)$ with derivation $D$ and may descend to $\C(R)$ since $x^2=1/R$. In the integral case we work over $\C(R)$ throughout.

Fix the jet monomials witnessing DA for each of the one or two series above, including powers of $x$ or \(R^{-1}\) after clearing denominators. Thus for each output $Y$ we have distinct formal monomials $M_j=X^{p_j}\prod_h Z_h^{e_{jh}}$, with $X=x$ or $R^{-1}$, whose evaluations on the jets of $Y$ are linearly dependent.

Form the matrix with entries $[X^n]M_j(X,Y,DY,\ldots)$ for all $n\ge0$. Every full column minor is a polynomial over \(\overline{\mathbb Q}\) in $T$ and $C$.

Here homogeneity has a different source. The two outputs in
the integral case are individually DA and their equations may have
unrelated degrees. Even for an inhomogeneous equation, replacing
$C$ by $zC$ multiplies column $j$ by $z^{d_j}$, where
$d_j=\sum_h e_{jh}$ may be zero. Every full column minor therefore
scales by $z^{\sum_j d_j}$. Both systems of minors vanish
simultaneously under any common nonzero rescaling of a solution.
The actual $T$ is transcendental by Lindemann's theorem \cite{lind}, since $\mu$ is positive rational. Thus over \(\overline{\mathbb Q}(T)\) all these equations have a common nonzero solution in an extension, by sending $T$ to its actual value and taking the actual $C$. Set the first coordinate to 1 by scaling. The ideal is proper, so by the weak Nullstellensatz it has a solution over the algebraic closure of \(\overline{\mathbb Q}(T)\) (equivalently use a maximal ideal and Zariski's lemma). This applies to the entire set of minors, with finitely many unknowns.

At this same vector each matrix has deficient rank, since a basis of the row space comes from finitely many rows. A null vector gives a nonzero equation by distinctness of the formal monomials.

Choose one place of the finite extension generated by the
coordinates over $T=0$. By Newton--Puiseux write $T=w^e$ and
multiply all coordinates by $w^{-\min_{C_i\ne0}\operatorname{ord}_w C_i}$.
They are now regular and some constant term survives. Repeat the
finite row basis construction after rescaling, since an inhomogeneous
equation need not survive unchanged.

Each output $Y$ belongs to $\C[[w,X]]$ by the terminating formula
or the path bound. The derivation preserves this ring and fixes $w$.
In a relation over $\C((w))(X)$ clear the denominators in $X$,
collect distinct monomials in $X$ and the jets, and divide by $w$
raised to the minimum valuation of their nonzero coefficients.
Reduction modulo $w$ now gives a nonzero differential polynomial
annihilating $Y_0=[w^0]Y$ over $\C(X)$. By transitivity
$(Y-Y_0)/w$ is again DA over $\C((w))(X)$. Iteration proves that
every $[w^j]Y$ is DA over $\C(X)$. This argument is formal.
In the terminating case take $m$ sufficiently large at the outset.
\end{proof}

\subsection{Recovering a negative or fractional logarithmic power}
Write $\LL[v^h]=\Gamma(h+1)R^{-h-1}$ for $h>-1$, extending
coefficientwise. In the terminating formula only $\ell=n$ survives
at $a=0$. Use $(2n)!/(4^nn!)=\Gamma(n+1/2)/\sqrt\pi$ and
reassemble the Taylor series at $t=-v$. Up to a nonzero common
factor the DA specialization is the formal Laplace image of
\[
 v^m(1-v)^{\alpha-1}\sum_i (-1)^i C_i(0)(-\log(1-v))^{\beta+i}.
\]
All surviving log powers are nonintegral. At least one survives.

For integral weights project each coordinate by
$\sum f_j w^j\mapsto\sum_{h\ge0}f_{eh}A^h$, where $A=w^e$.
Write $c_i(A)=\sum_{h\ge0}c_{ih}A^h$ for the projected amplitudes.
This projection is $\C[[A]]$-linear, though generally not
multiplicative. It commutes with the linear reduction, so each
coefficient of the projected pair is DA and some $c_{i0}\ne0$.
Increasing $m$ by one acts by the regular map
\[
 (V,W)\longmapsto(D_R V+AW/R,\ V+D_R W-W/R),\qquad D_R=D=d/dR .
\]
This too commutes with projection and preserves coefficientwise DA.
Thus no new specialization is required.
Put \(b_i=\beta+i\). Apply the pair operator
\[
 \nabla(V,W)=(\partial_A V+W,\ \partial_A W+RV/A)
\]
For a reduced monomial $T_j$, $j\ge0$, this gives the pair of $T_{j-1}$. For $j=0$ this is immediate, for $j=1$ use $(A/R,-1/R)$, where the two entries after application are $0,1$.
Writing $C_j^*$ for the reduced pair, induction for $j\ge1$ gives
\[
 R\nabla C^*_{j+1}=C^*_{j-1}+A C^*_{j-2}-(j+1)C^*_{j-1}=R C^*_j.
\] Thus on an amplitude divisible by $t$ the operation reduces $\partial_A+1/t$ on that amplitude. The series operations are locally finite at every $R^{-1}$ degree by the path bound.
Apply $\nabla+1/2$ a total of $L$ times.
Choose $m$ so \(m+\beta\ge L\). The logarithmic derivative of the exponential in $H$ with respect to $A$ is $1/U-1/t-1/2$. Thus the recurrence and the product rule replace \(\sum c_i(A)U^{b_i}\) by
\(\sum_i(\partial_A+1/U)^L c_i(A)\,U^{b_i}\).
All intermediate inputs before an application are divisible by $t$, so the apparent poles cancel, and the output constant term uses only the first $L+1$ DA Taylor coefficients. At $A=0$ the Laurent polynomial in $U$ is
\[
 \sum_{i=0}^{b}\sum_{h=0}^L (L)_h c_{ih} U^{b_i+h-L},
 \qquad (L)_h=L!/(L-h)!,
\]
where $i$ ranges over all components and \(0\le h\le L\). Let \(q_0=\min\{b_i+h:c_{ih}\ne0\}\). The coefficient at \(q_0-L\) for large $L$ is a nonzero polynomial in $L$, since the participating $h$ are distinct and falling factorials have distinct degrees. Choose $L$ large so this coefficient survives and \(q_0-L<0\). This choice precedes the final enlargement of $m$.
For example, at cusp zero the amplitude of $E_2j$ is
$-A/U^2+12/U$ at $A=4\pi^2$. With this polynomial dependence on $A$
the coefficient of $U^{-1-L}$ is $12-L$, zero at $L=12$ and
nonzero for every $L\ge13$. This illustrates the need to avoid
the finite root set without prescribing the point supplied by the minors.

At $A=0$ the second coordinate divided by $R$ gives the Laplace image by \(t=-v\), since the second coordinate of $T_j$ there equals $(-1)^j j! R^{-j}$ by the recurrence. There can be nonnegative integral log powers as well. Subtract them individually. Their Laplace images are $D$-finite because \(v^m(1-v)^{\alpha-1}\log^j(1-v)\) lies in a finite derivative span over \(\mathbb C(v)\), hence has polynomial-recursive Taylor coefficients by coefficient comparison, preserved by multiplication by factorials and conversion back to a differential equation. A nonempty sum of strictly negative log powers remains.

\subsection{The first branch cut}
The contradiction comes from looking just beyond $v=1$. A product
of Laplace images becomes a convolution. Near the first cut only
one factor at a time can cross it, since the arguments of the
factors are nonnegative and sum to less than two. Consequently the
jump of a nonlinear equation is linear in the jump of the density.
The remaining task is to prove that the resulting integral cannot
vanish, even if its first several moments cancel.

In either case enlarge $m$ as above so that $m+\gamma\ge0$ for
every remaining power. Apply $(1+D)^N$ to multiply the density
by $(1-v)^N$, choosing $\rho=\lambda-1+N>0$. We now have a DA series
\[
 Y=\LL[g],\quad g(v)=v^m(1-v)^\rho\sum_{\gamma}d_\gamma(-\log(1-v))^\gamma,
 \quad \gamma\in\tfrac12\mathbb Z\setminus\mathbb Z_{\ge0},
\]
with a finite nonempty set of distinct powers and nonzero coefficients.
Use $l$ for the order of an equation below.
\subsection*{Convolution of fractional powers}
For functions on a radial segment write
$(f*h)(z)=\int_0^z f(u)h(z-u)\dd u$. For $\alpha,\beta>-1$
the beta integral gives
\[
 (v^\alpha*v^\beta)(z)=
 \frac{\Gamma(\alpha+1)\Gamma(\beta+1)}
 {\Gamma(\alpha+\beta+2)}z^{\alpha+\beta+1}.
\]
Consequently $\LL$ changes convolution to multiplication and is
injective. The identity extends to convergent Puiseux germs with
these initial exponents by absolute convergence on smaller segments.
In particular $D^jY$ has density $g_j(v)=(-v)^jg(v)$ and $R^{-1}$
has density $1$. Choose a nonzero polynomial relation $F(R^{-1},Y,DY,\ldots,D^lY)=0$
of least total jet degree, clearing denominators and multiplying by
$R^{-1}$ so every monomial contains that factor. The degree is
positive. Write $B_j$ for the inverse density of the evaluated
partial $F_{Z_j}$ with respect to jet $j$. Some $B_j$ is nonzero,
since a nonzero polynomial partial has strictly smaller degree.
A monomial in a partial with $k\ge1$ constant densities and $r$
remaining jet factors of orders $i_1,\ldots,i_r$ starts at exponent (here $\gamma$ denotes the smallest power)
\[
 k-1+(1+m+\gamma)r+\sum_{\nu=1}^r i_\nu\ge0.
\]
This includes the constant density when $k=1,r=0$. Thus every
$B_j$ has a convergent series in $\sqrt v$ for $|v|<1$ on the
chosen branch. The extra $R^{-1}$ avoids any point mass.

\begin{lemma}\label{jump}
For $0<\delta<1/4$, put $h(w)=g(1+w+i0)-g(1+w-i0)$. Then
\begin{equation}\label{corner}
 0=\int_0^\delta K(v,\delta-v)h(\delta-v)\dd v,\qquad
 K(v,w)=\sum_{j=0}^l B_j(v)(-1-w)^j.
\end{equation}
\end{lemma}
\begin{proof}
The inverse density of the relation vanishes as a convergent germ.
For each convolution of $N$ factors $f_i$ its continuation is
\[
 z^{N-1}\int_{\substack{t_i\ge0\\\sum t_i=1}}
 \prod_{i=1}^N f_i(zt_i)\dd t_1\cdots\dd t_{N-1}.
\]
Use the principal logarithm and powers positive on $(0,1)$.
In the upper half-plane $-\log(1-z)$ has positive imaginary part,
and below it has negative imaginary part. These straight simplices
therefore continue the zero identity on both sides, by holomorphy
on compact subsets and the integrable behavior at zero.

Let $z=z_0\pm i\epsilon$, $z_0=1+\delta$. The factors
remain uniformly bounded near zero since $m+\gamma\ge0$ for all powers.
Near $1$ the positive power $\rho$ dominates any logarithmic
growth. Away from these points all boundary values on this
segment are locally bounded on each bank. Thus dominated
convergence gives the boundary limits.

Where all $z_0t_i<1$ the boundary values agree pointwise. The
hyperplanes of equality have measure zero. The remaining regions
$z_0t_i>1$ are disjoint. In such a region the other arguments sum
to $v=z_0(1-t_i)<\delta$. Their integral with the induced scaling
is precisely their convolution at $v$ (the factor $z_0\dd t_i$
becomes $-\dd v$). A constant density has no jump, and a chosen
$g_j$ contributes $(-1-\delta+v)^jh(\delta-v)$. Summing over
choices counts each occurrence of a repeated variable, giving
exactly the polynomial partials in \eqref{corner}.
\end{proof}

\subsection*{A logarithmic obstruction}
The polynomial $(1+w)^mK$ in $w$ is nonzero by independence of the powers
of $-1-w$. Let $b$ be the smallest total degree of a nonzero term
$v^{i/2}w^j$ in it. Uniformly for $0\le t\le1$,
\[
 (1+\delta(1-t))^m K(\delta t,\delta(1-t))=\delta^b\big(P_0(t)+O(\sqrt\delta)\big).
\]
Here $P_0$ is a polynomial in $\sqrt t$ and $1-t$. It is not
identically zero, since scaling from $v+w=1$ recovers the entire
leading homogeneous part on the positive quadrant.

After moving $(1+w)^m$ into the kernel, the remaining jump is
$w^\rho J(-\log w)$ where
\[
 J(y)=\sum_\gamma d_\gamma\left(e^{-i\pi\rho}(y+i\pi)^\gamma-
 e^{i\pi\rho}(y-i\pi)^\gamma\right).
\]
Let $\gamma$ now denote the largest power. Normalize its coefficient to one. For nonintegral $\rho$ its first term is $-2i\sin(\pi\rho)y^\gamma$. For integral $\rho$ the leading powers cancel and the first surviving term is $2i\pi(-1)^\rho\gamma y^{\gamma-1}$. Put $p=\gamma$ when $\rho\notin\mathbb Z$ and $p=\gamma-1$ when $\rho\in\mathbb Z$.
Here $\gamma\ne0$ since $\gamma\in\tfrac12\mathbb Z\setminus\mathbb Z_{\ge0}$.
In both cases $p\notin\mathbb Z_{\ge0}$, so every derivative has nonzero leading term of order $y^{p-r}$ by the convergent binomial expansion at infinity.

Some least moment $M_r=\int_0^1 P_0(t)(1-t)^\rho(-\log(1-t))^r dt$ is nonzero. Otherwise the Mellin integral with extra weight $(1-t)^z$ has all derivatives zero at $z=0$, hence vanishes by analyticity for $\re z>-1-\rho$ and then polynomial approximation of $\overline{P_0}$ gives zero weighted norm. Put $u=-\log(1-t)$ and $L=-\log\delta$. After division by $\delta^{1+b+\rho}$ Taylor expansion at $L$ gives
\[
 0=M_r J^{(r)}(L)/r!+O(L^{p-r-1}+\sqrt\delta L^p).
\]
Indeed for $y=L+u$, $u\ge0$, a power $y^c$ is bounded by $L^c(1+u)^{\max(c,0)}$ for $L\ge1$, and every such log moment is integrable. In the Taylor remainder use $c=p-r-1$ with the extra
factor $u^{r+1}$, and in the kernel error take $c=p$.
Relative to the first term the bound is
$O(L^{-1}+\sqrt\delta L^r)=o(1)$, a contradiction.
This proves the polar case, including $E_2j$, $E_2/\eta$ and
$E_2^2/\eta$, where the additional powers at the same exponential rate
must be retained.

\section{Finite square classes by Gaussian Fourier inversion}
We prove Theorem~3 directly. In place of a congruence hypothesis
we use periods of Fourier transforms of measures on the individual
grids. This also detects the derivative order through the highest
derivative of a point mass.

We first recall why distinct squarefree radicals
are linearly independent over $\Q$.
The prime square classes
in the factorizations of the radicands are independent by valuations. For clarity,
adjoining their square roots successively doubles the field degree
at each step. If a new prime had a square root in the previous
field, that root would be an eigenvector for every independent sign
change, since its square is fixed. By induction the products of
previous roots form a basis with distinct sign characters, so the
root would be a rational multiple of one such product, impossible
by valuation. This also proves the asserted independence, including
the empty product.
\subsection{Gaussian identity}
A sequence supported on squares becomes a lattice of point masses
when we take square roots of the indices. Fourier transformation
turns a lattice into periodicity, while modular inversion prescribes
the local singularities of the same transform. We compare these two
descriptions at a single nonzero point. In particular we will never
need to decide what distribution might be concentrated at zero.

Assume finite support in the sense of finitely many classes. We may assume \(k>0\) by Section~4. The expansion cannot be a nonzero constant function. Indeed take a positive integer $c$ with \(\gamma=\left(\begin{smallmatrix}1&0\\c&1\end{smallmatrix}\right)\) in the group. All positive multiples also work. At a fixed $Z$ with \(F(Z)\ne0\), divide the transformation by the multiplier and \(J^k\), \(J=cZ+1\). For a constant $F$ the right side expressed as a polynomial in \(c/J\) must tend to zero as $c$ grows, giving a possible cancellation at \(1/Z\). To exclude it for every $Z$, use instead the same matrices with bottom right \(1+cM\) by right multiplication by a fixed translation \(T^M\) in the group. The limits \(1/(Z+M)\) are infinitely many, forcing the polynomial with constant term $F(Z)$ to vanish identically. This also handles any finite Fourier polynomial since it is bounded at bounded nonnegative height.

Fix one such $c$, and write \(\sigma_d=\sqrt{2d/H}\). Use Fourier kernel \(e^{-2\pi i xy}\). Let \(\mu\) be the even tempered measure with mass \(a(0)\) at zero and half of \(a(n)e^{2\pi i n/(cH)}\) at each \(\pm\sqrt{2n/H}\) for positive $n$. Polynomial growth suffices. It is a finite sum of measures on \(\sigma_d\mathbb Z\), assigning zero's mass to any one grid. Thus \(\widehat\mu\) is a sum of periodic distributions of periods \(1/\sigma_d\), by multiplying the original measures by the corresponding characters.

Set \(\tau=1/c+i/t,\ Z=-1/c+it/c^2,\ t>0\). The Fourier transform of the Gaussian and Section~4 for \(\gamma\) give
\[
 \langle\widehat\mu,e^{-\pi t y^2}\rangle
 =t^{-1/2}F(\tau)=
 \sum_{n\ge0}\sum_{j=0}^r A_{nj} t^{k-1/2-j}e^{-\pi t x_n^2},
 \qquad x_n=\sqrt{2n/H}/c .
\]
Enlarge $H$ in advance to clear the common translation multiplier for every component. The coefficients grow at most polynomially and
\(A_{n0}=C a(n)e^{-2\pi i n/(cH)}\) with fixed \(C\ne0\), since \(\gamma\) is in the group. Companion coefficients need not be supported on the same grids.

Push \(\widehat\mu\) forward by \(u=y^2\), acting on a Schwartz test \(\phi\) by \(\phi(y^2)\). With \(s=\pi t\), the resulting distribution is
\[
 \sum_{n,j} A_{nj}\pi^{-\nu_j}
 R_{-\nu_j}(u-x_n^2),\qquad
 \nu_j=k-1/2-j,\quad R_b(u)=u_+^{b-1}/\Gamma(b).
\]
For \(b>0\) this is the usual function, extended to real $b$ by \(R_b=\partial^m R_{b+m}\) with \(b+m>0\). The definition is independent of $m$ by integration by parts and \(R_{-h}=\delta^{(h)}\) for nonnegative integers $h$. Its Laplace transform is \(s^{-b}\). The sum is locally finite and tempered by polynomial growth and the fixed derivative orders. Both transforms are holomorphic for \(\Re s>0\) (cut off smoothly to the left of the support), agree on the positive axis and hence everywhere there. Fourier uniqueness after damping by \(e^{-u}\) proves equality. The map $\phi\mapsto\phi(y^2)$ is continuous on Schwartz space
by the chain rule. Write $P=(y^2)_*\widehat\mu$. For either sign
$\epsilon$ and $\phi\in C_c^\infty(\{y:\epsilon y>0\})$, evenness gives
\[
 \langle\widehat\mu,\phi\rangle
 =\tfrac12\langle P,\phi(\epsilon\sqrt u)\rangle ,
\]
where the test on the right is extended by zero through the origin.
Indeed its composition with $y^2$ is the sum of $\phi$ and its
reflection. Thus $\widehat\mu=|y|P(y^2)$ on each open half-line.
No pullback at the critical point is required.

\subsection{Integral weight is impossible}

For integral $k$ all \(\nu_j\) are half-odd-integral. Around any positive \(x_n\), the distribution on the right of the point, modulo a real analytic background, is the germ
\[
 y\sum_j B_{nj}(y^2-x_n^2)^{-\nu_j-1},\qquad
 B_{nj}=A_{nj}\pi^{-\nu_j}/\Gamma(-\nu_j).
\]
The earlier terms are analytic there, later terms absent locally. Fix $x=x_n>0$ with $a(n)\ne0$ and put $p=k+1/2$.
For each grid choose a positive multiple $h_d$ of $1/\sigma_d$.
The product $\prod_d(1-T_{h_d})$ annihilates $\widehat\mu$, where
$T_h f(y)=f(y+h)$. Group the subset sums $h$ with signed
multiplicities $s_h$, so $s_0=1$. On a small right interval
$w=y-x>0$ we obtain
\[
 0=w^{-p}G(w)+A(w),\qquad
 G(w)=\sum_{x+h=x_{n'}}s_h(x+h+w)
 \sum_j B_{n'j}w^j(2(x+h)+w)^{-p+j}.
\]
Both $G$ and $A$ are holomorphic in a disk about zero by local
finiteness at the finitely many translated centers. No negative
root equals $x+h>0$. Continuation once around zero in the punctured
disk changes only the sign of $w^{-p}$. Subtraction gives $G=0$
on the disk.

Continue $G$ alone to $\C\setminus(-\infty,-2x]$, using the
determinations positive on the positive axis. Multiply by
$(2x+w)^p$ and let $w\to-2x^+$. Each positive shift contributes
zero since its second base tends to $2h>0$. For $h=0$ only $j=0$
survives, giving $0=-xB_{n0}$, a contradiction.

\paragraph{A collision at the reflected point.}
For $H=c=1$, $n=1$ and $x=\sqrt2$, the shift $h=2x$ is a period
multiple for grid one. The $n'=1$ radicand $(3x+w)^2-x^2$ vanishes
at $-2x$ but is regular and nonzero at zero. Its term belongs to
$A$. Only $n'=9$, with radicand $w(6x+w)$, can enter $G$ at this
shift. The continuation of $G$ requires no continuation of $A$.

\subsection{Half-odd-integral weight forces periodic unary coefficients}

Now \(k=l+1/2\). Since \(r\le k/2\), \(0\le j\le l\). Away from zero the distribution is supported on the discrete points \(\pm x_n\) with derivatives through order $l$. At \(x_n>0\) the coefficient of \(\delta^{(l)}(y-x_n)\) is
\[
 \frac{\pi^{-l} A_{n0}}{2^{l+1}x_n^l}.
\]
Indeed the highest derivative in \(|y|\delta^{(l)}(y^2-x_n^2)\) contributes \(x_n/(2x_n)^{l+1}\), and $j$ positive gives strictly lower orders. At the negative point the coefficient is multiplied by \((-1)^l\) by evenness. Thus the highest coefficients away from zero live on the original finite union of rescaled grids, even if the lower derivatives do not.

To see the coefficient explicitly, test the positive half against $\varphi$ supported near $x_n$. The highest derivative comes from $\tfrac12(-1)^l\partial_u^l\varphi(\sqrt u)$ at $u=x_n^2$. Its coefficient on $\varphi^{(l)}(x_n)$ is $(-1)^l/(2(2x_n)^l)$, before multiplying by $\pi^{-l}A_{n0}$.

For each $d$ take a positive common multiple \(h_d\) of \(1/\sigma_d\) and \(\sigma_d/c\), possible since their ratio is rational. Apply the same difference identity at a nonzero point \(y=m\sigma_d/c\) of this grid, $m$ signed integral. Use any positive multiple of \(h_d\) as the $d$ shift, provided the endpoint is nonzero. Choose the other positive period multiples so that any subset involving another grid gives a point with at least two nonzero radical coordinates. Indeed the $d$ coordinate stays nonzero and the others cannot cancel by rational independence of distinct squarefree radicals as proved above. Such points are outside every active grid and are nonzero.

Comparing only the order $l$ delta coefficients proves equality between the two $d$ endpoints. For the least positive index step $P_0$ allowed by the two grids, the shift $2P_0$ takes $m=-P_0$ directly to $m=P_0$ without evaluating at zero. Thus all nonzero multiples of $P_0$ agree. Consequently the signed sequence of highest coefficients is periodic off zero, extending to the zero residue by periodicity. Removing the rational phase \(e^{-2\pi i dm^2/(cH)}\), itself even and periodic, yields precisely the asserted parity and formula for \(b_d\).

For completeness, these sequences give actual unary forms. Write \(l=2a+e,\ e=0,1\). For each $d$ use half the bilateral sum of \(m^e b_d(m)e^{2\pi i dm^2\tau/H}\), with \(m^0=1\), then take \(a\) derivatives scaled by \((H/(2\pi i d))^a\). The result agrees at every positive index.

We check modularity for arbitrary periodic coefficients. With \(x=\sigma_d m\), choose \(L=\sigma_d M\mathbb Z\) for a period multiple $M$ so that \(\sigma_d^2 M\) is integral and \(N=\sigma_d^2 M^2\) even. The undifferentiated series is a linear combination of
\[
 \sum_{x\in L+h/\sqrt N}x^e e^{\pi i\tau x^2},\qquad h\bmod N .
\]
Translation acts by diagonal \(e^{\pi i h^2/N}\). Poisson summation and one Gaussian differentiation for $e=1$ give inversion up to a root of unity by \(\tau^{e+1/2}\) times the normalized finite Fourier matrix (either sign convention agrees up to parity).

These matrices generate a finite group. In fact they normalize the finite group generated by cyclic shift, diagonal \(e^{2\pi i h/N}\) and scalar \(e^{\pi i/N}\), as seen by conjugating the two generators. Its commutant is scalar by the distinct diagonal and cyclic shift. The conjugation kernel is therefore scalar and finite since generator determinants are roots of unity (Fourier fourth power is identity). Include the finite scalar phases from square roots. Thus a finite-index subgroup acts trivially after the weight factor up to finite scalar, with holomorphic cusp expansions by the same transformations. To see finite index even without choosing a presentation, there are only finitely many slash translates up to the finite square-root signs, and one takes their stabilizer.

Derivatives raise weight by two with the usual polynomial correction obtained by the chain rule. On a common finite-index subgroup the multiplier systems can be matched by killing their finite-order ratios, which are characters at the same weight. The difference from $F$ is now a constant quasimodular form of positive weight, hence zero by the argument above.

For \(a>0\) a nonzero such sum cannot be modular. It is the $a$th derivative of a single nonzero modular combination of weight \(w=e+1/2\) after absorbing scalars. Its highest correction is proportional to \(w(w+1)\cdots(w+a-1)\) times that combination, by induction differentiating the transformation (the correction variable \(c/(c\tau+d)\) has derivative minus its square). Uniqueness excludes depth zero. This proves the claim. In particular a classification by undifferentiated unary series alone is false for quasimodular forms, already for \(q\partial_q\theta_3\).

\subsection{Passing to other cusps}

The leading component is the same polynomial in \(E_2\) with the modular coefficients slashed. This action is invertible up to scalar choices of square roots. In particular a nonzero positive-weight $F$ never has zero or constant leading component. Moreover leading transformation commutes with taking the top weight factor of an ordinary derivative. Explicitly differentiate \(F(\sigma Z)=J^k\sum(c/J)^j F_{\sigma,j}(Z)\) and multiply by \(J^2\). The term at \(j=0\) after factoring \(J^{k+2}\) is \(F'_{\sigma,0}\). The unary vector transformations just proved preserve the finite-grid class, as do their derivatives. Thus finite support at one cusp is equivalent to this representation at infinity and then at every cusp. Lower correction terms of those derivatives also have finite support by the same differentiation rule. This resolves the support question for either the leading series or the union of all components. It concerns squarefree parts, not necessarily squarefree indices. For instance a dilation by 4 can remove all squarefree indices.

\section{Holomorphic forms and exponential compositions}
\subsection{Oscillations at the cusp zero}
At a holomorphic cusp there is no growing polar term to isolate.
Instead each positive Fourier index contributes two oscillations
of the same order in $s$. We retain them all. The derivative in
the normalization below suppresses the zero mode, and the
exponential damping in the index will allow us to vary the phases
independently across square classes.

Use $\sigma=S$ in Section~4. With a common dual width the
ordinary series at $q=e^{-u}$ is a finite sum of terms
\begin{equation}\label{mod}
 e^{\alpha u}u^{-w}\Big(c_0+\sum_{n\ge1}c_n e^{-B_n/u}\Big),
 \qquad B_n=bn,\quad b>0,\quad w=k-j ,
\end{equation}
up to a finite Laurent polynomial whose extraction contributes
only a polynomial. The $c_n$ are polynomially bounded and the
component $w=k$ is the leading transform up to a nonzero scalar.
Take $a_0$ a nonnegative integer exceeding $k-1/2$. At $R=s^2$ set
\[
 G(s)=s^{3/2-k+a_0}D^{a_0}(e^{-R}E(R)).
\]
For the leading component set
\[
 \omega_n=2\sqrt{B_n},\qquad \phi=\pi/4-\pi k/2,\qquad
 A_n=\frac{c_n}{2\sqrt\pi} B_n^{1/4-k/2}e^{-B_n/2}.
\]
We claim that for every fixed $j\ge0$,
\begin{equation}\label{limit}
 G^{(j)}(s)=\sum_{n\ge1} A_n\sum_{\epsilon=\pm1}
 (i\epsilon\sqrt{B_n})^{a_0}(i\epsilon\omega_n)^j
 e^{i\epsilon(\omega_ns+\phi)}+o(1).
\end{equation}
For each evaluation point $S>0$, periodicity makes the full
extraction in \eqref{cauchy} at $\xi=1$ independent of its positive
abscissa. Fix that abscissa at $S^{-2}$ throughout a neighborhood
of $S$. Split by normal convergence of \eqref{mod} on this fixed
segment. Let $I_w(s;b)$ denote the component integral at abscissa
$b$ after the common $R$ differentiation of the extraction for
$e^{-R}E(R)$, normalized by $s^{3/2-w+a_0}$. We estimate
\[
 J_{w,j}(S)=\left.\partial_s^j I_w(s;S^{-2})\right|_{s=S}.
\]
No endpoint is differentiated. Finite Laurent edits give exponentially
small normalized jets. Below we write $s$ for the evaluation point.
Put $\rho=3/2-w+a_0$,
$h=e^u-1$. Differentiation inserts the factor
\[
 P_j(s,u)=s^{-\rho}\ee^{-s^2h}\partial_s^j(s^\rho\ee^{s^2h}).
\]
It is a sum of constant multiples of $s^{2k-j}h^k$ for
$0\le k\le j$, with top term $(2sh)^j$. The $R$ derivatives
also insert $h^{a_0}$, independent of $s$ at fixed $u$.
For the zero mode deform to $\re u=-1$, indenting the negative
cut at radius $1/R$. Keep the contour fixed while taking jets
at the evaluation point. Before normalization the small circle
costs $O(R^{w-a_0-1})$ and the banks cost at most a constant times
\[
 \int_{1/R}^1 t^{a_0-w}(1+Rt)^j e^{-cRt}\dd t
 =O_j(R^{w-a_0-1}).
\]
Here the polynomial covers the $j$th derivative as in $P_j$,
with the new normalization exponent. The outer edges remain
exponentially small. Thus the normalized cost is
$O(s^{w-a_0-1/2})=o(1)$.

For the positive modes put $u=s^{-2}+iv/s$,
$Z=s^{-1}+iv$, $B=B_n$. Apart from $c_n/(2\pi)$ each integral is
\[
 \sqrt s\int_{-\pi s}^{\pi s} Z^{-w}e^{\alpha u}(sh)^{a_0}P_j(s,u)
 \exp\{s^2h-sB/Z\}\dd v .
\]
Uniformly for $s\ge1$, the factor
\[
 F_j=e^{\alpha u}(sh)^{a_0}P_j(s,u)
 \quad\text{satisfies}\quad
 |F_j|+|\partial_v F_j|\ll_j (1+|v|)^{a_0+j}.
\]
Indeed $|sh|\ll1+|v|$, $\partial_v(sh)=i e^u$ and the terms of
$P_j$ are multiples of $s^{k-j}(sh)^k$ with $0\le k\le j$.
This bound excludes $Z^{-w}$. The exponential in braces has modulus
at most
\begin{equation}\label{bound}
 C\exp\left(-2v^2/\pi^2-B/(v^2+s^{-2})\right).
\end{equation}
Here $w\ge0$ since the depth is at most half the weight.
On $|v|<s^{-1}$ we use $|Z^{-w}|\le s^w$ without differentiating.
By \eqref{bound} this part, including $\sqrt s$, contributes
$O_j(s^{w-1/2}e^{-Bs^2/2})$, negligible even after summing against
$|c_n|$ since $B=bn$.

For $|v|\ge s^{-1}$ extract the phase $\ee^{is\psi(v)}$ with
$\psi(v)=v+B/v$. On compact subsets away from zero, the remaining
amplitude converges with two derivatives, for fixed $B$, to
\[
 a_j(v)=(iv)^{a_0-w}(2iv)^j\exp(1-v^2/2-B/v^2).
\]
This follows by Taylor expansion in $1/s$. To justify summation
we give a bound independent of $s$. The derivative in $v$ of the
residual exponent is
\[
 is(\ee^u-1)+isB\big(Z^{-2}+v^{-2}\big),
\]
of size $O(1+|v|+B/|v|^3)$, using $|Z-iv|=s^{-1}$.
On a positive or negative dyadic interval $V\le |v|\le2V$,
intersected with $s^{-1}\le|v|\le\pi s$, we have
\[
 |Z^{-w}|\le V^{-w},\qquad |\partial_v Z^{-w}|\le wV^{-w-1}.
\]
The supremum plus total
variation of the amplitude is therefore bounded by
\[
 C(1+V+V^{-1}+B)^M\exp(-cV^2-cB/V^2)
\]
for fixed $C,M,c>0$. This follows from \eqref{bound} and the
product rule, including the interval length in the polynomial.
Since $|\psi''|=2B/|v|^3$, the second derivative estimate for
oscillatory integrals \cite[Ch.~VIII]{stein} bounds the contribution
including $\sqrt s$ by this expression times $C(V^3/B)^{1/2}$.
These bounds are summable over dyadic $V$ and $n$ even after
multiplication by $|c_n|$. Indeed part of the exponential supplies
$\exp(-c'\sqrt B)$, and the rest controls both ends of the dyadic
sum since $B\ge b$.

It remains to evaluate each fixed mode on compact intervals
containing the two critical points in their interiors. The preceding
bounds make the omitted tails arbitrarily small. Away from critical
points integration by parts gives $o(1)$ after normalization.
At $v=\epsilon\sqrt B$ one has $\psi=2\epsilon\sqrt B$,
$\psi''=2\epsilon/\sqrt B$. The stationary phase formula
\cite[Ch.~VIII]{stein} applies with the limiting amplitude
(the compact amplitude error is $O_B(s^{-1})$). The Gaussian factor
including the measure is $B^{1/4}\ee^{i\epsilon\pi/4}/(2\sqrt\pi)$.
The amplitude there contributes
$(i\epsilon\sqrt B)^{a_0}B^{-w/2}\ee^{-i\epsilon\pi w/2}(2i\epsilon\sqrt B)^j\ee^{-B/2}$.
Thus $J_{w,j}(S)=O_j(1)$ for every component. Restoring the
common normalization multiplies $I_w$ by $s^{w-k}$, so its
contribution to $G^{(j)}(S)$ is
\[
 \sum_{i=0}^j\binom ji(w-k)_{\underline{i}}\,
 S^{w-k-i}J_{w,j-i}(S),
\]
where the subscript denotes a falling factorial. Every term tends
to zero for $w<k$. For $w=k$ only $i=0$ contributes, proving
\eqref{limit}.

\subsection{Infinitely many active classes}
If $E$ were DA then so would $G$ be over $\C(s)$.
Write an equation after clearing denominators as
\[
 \sum_{k=0}^N s^k Q_k(G,G',\ldots,G^{(m)})=0,\qquad Q_N\ne0.
\]
The jets are bounded by \eqref{limit}. Dividing by $s^N$
shows that $Q_N$ evaluated on the trigonometric sums in
\eqref{limit} tends to zero.

Write $n=d\ell^2$ uniquely with $d$ squarefree. Since
$\omega_n=\ell\omega_d$, replacing $\omega_ns$ by $\ell\theta_d$
in those sums defines a complex vector $\mathbf V(\theta)$ of length
$m+1$ on the product of the phase circles. All series, including
their angle derivatives of any fixed order, converge absolutely
and uniformly by exponential decay.
The frequencies $\omega_d$ are rationally independent by Section~5.
The continuous flow $s\mapsto(\omega_ds\bmod 2\pi)_d$ visits every
open set in every finite projection at arbitrarily large times.
Indeed the time average of each nonconstant character tends to
zero by independence, and trigonometric polynomials approximate
continuous functions uniformly. Applying this to a nonnegative
function supported in the open set proves the assertion. Uniform
convergence now gives
\[
 Q_N(\mathbf V(\theta))=0\quad\text{for every }\theta.
\]
Suppose infinitely many classes occur. Fix all but $m+1$ active
angles and choose one positive harmonic $\ell_d$ in each free
class. The Jacobian column for $\theta_d$ depends only on that
angle. Its coefficient at $\ell_d$, with $n=d\ell_d^2$, is
\[
 i\ell_d A_n e^{i\phi}(i\sqrt{B_n})^{a_0}
 (1,i\omega_n,\ldots,(i\omega_n)^m)^{\mathsf T}.
\]
The corresponding coefficient of the determinant is the determinant
of these columns, nonzero by Vandermonde. Gaussian decay in the
harmonics gives holomorphic extension in the free angles. Successive
one-variable uniqueness extends the polynomial identity to complex
angles. The complex inverse function theorem then forces $Q_N$ to
vanish on an open set, a contradiction.

\subsection{Filtering finitely many classes}
By Theorem~3 finite support in square classes at zero implies the
same property at infinity.
Choose any active index \(n_*=d_*j_*^2>0\) before stripping, on a cleared integer grid. For each other $d$ pick a prime $p$ dividing exactly one of $d$ and \(d_*\). Impose
\[
 n\equiv n_*\pmod {p^{v_p(n_*)+1}}.
\]
This fixes the valuation and hence excludes that other grid by parity, even when the chosen index has large square factors. Combine by least common multiple $M$ ($M=1$ for a single grid). Infinitely many active $j$ remain on the chosen grid by periodicity. If the cleared index is \(n=L(m+\alpha)\) for the original EGF index $m$, the restriction is a periodic mask in $m$ of period $M$. A finite Fourier expansion of the mask realizes the filtered EGF as a linear combination of rotations, hence DA if the original were DA.

The surviving indices are \(m=d_*j^2/L-\alpha\) with eventually quasipolynomial weights \(j^l b_{d_*}(j)\) times periodic masks for the congruence and integrality.
Indeed we take $L$ integral with $L\alpha$ integral. The chosen
residue of $j$ repeats after a multiple of the periods of $b_{d_*}$,
$M$ and $L$, even if the original active exponent preceded the
stripped starting index. It remains to prove the following result.

\subsection{A factorial obstruction for one quadratic grid}

\begin{lemma}[One quadratic grid]\label{onegrid} Let \(m_j=a j^2+bj+c\) with rational coefficients and $a>0$. Take $j$ positive with eventually quasipolynomial weights \(c_j\) (a polynomial on each residue class of some fixed period), zero where the index is inadmissible, nonzero infinitely often. Use only nonnegative integral \(m_j\) with nonzero weight. Then
\(\sum c_j z^{m_j}/m_j!\) is DT. \end{lemma}
Finite changes are harmless. The result includes a rational linear shift of the lattice after clearing denominators. Section~\ref{shared} treats finite mixtures of grids with a common
shift and quasipolynomial weights.

\subsection{Separating colliding factorial products}
Consider offsets $(0,3,3)$ and $(1,1,4)$. Both sum to $6$ and
both have sum of squares $18$. They therefore contribute to the
same coefficient for every quadratic grid and every centre $N$.
Even the leading Gaussian approximation to their factorial products
agrees. To distinguish them we shall continue the gamma factors
into a second sector. Reflection introduces an exponential whose
size records each offset separately.

We prove Lemma~\ref{onegrid} in two steps. Use a complex variable $N$ tending to infinity, \(M=aN^2,\ m=m_{N+j}\) for each fixed real offset $j$. Set
\[
 h_j=\sqrt{2\pi M}\,e^{-M}M^m/\Gamma(1+m).
\]
\begin{proposition}[Independence of factorial products]\label{factorials}
The formal expansions of distinct monomials in finitely many \(h_j\)'s are linearly independent over $\mathbb{C}(N)$.
\end{proposition}
\begin{proof}
Use the branch of \(\log M\) real on the positive axis and continue counterclockwise. On closed subsectors of \(|\arg N|<\pi/2\), Stirling's formula with remainder~\cite[Sec.~5.11]{dlmf} gives
\[
 \log h_j\sim (m-M)-(m+1/2)\log(m/M)
 -\sum_{k\ge1}\frac{B_{2k}}{2k(2k-1)m^{2k-1}} .
\]
The first expression is analytic at \(1/N=0\) after cancellation. Its constant is \(-(2aj+b)^2/(2a)\). On \(0<\arg N<\pi\) replace the reciprocal gamma by
\(\Gamma(-m)e^{-i\pi m}/(2\pi i)\) and denote the result by \(\tilde h_j\). Stirling gives the identical expansion since \(\log(-m)=\log m-i\pi\) on the continued branches and the correction powers are odd. The reflection identity on the overlap is exactly
\[
 h_j=\tilde h_j(1-e^{2\pi i m}).
\]
Here \(\tilde h_j\) is regular for large $N$ on closed interior sectors. Both expansions have remainders bounded by \(C B^k\Gamma(1+k/2)|N|^{-k}\) through degrees $<k$. Indeed the Stirling log remainder through inverse order $l$ is bounded by \(C B^l l! |m|^{-l}\) with adjustment by one order if necessary from the next odd power, uniformly away from the cut. Truncate at inverse order \(\lceil k/2\rceil\), Taylor expand the analytic factors of \(m^{-l}=N^{-2l}(m/N^2)^{-l}\) on a fixed small disk and sum geometric Cauchy bounds.

To justify exponentiation, proceed in two regions. In $x=1/N$ truncate the logarithm before degree $k$. On $|x|\le c/\sqrt k$ the truncation is uniformly bounded by a geometric sum for small $c$, by the same coefficient estimates. Its exponential has Taylor tail bounded on the half disk by $C( \sqrt k|x|/c)^k$ by Cauchy, and replacing the truncated logarithm by the actual one costs at most a constant times its error since both are bounded.

Outside that half disk the actual exponential is bounded. The formal exponential coefficients obey the same Gevrey bound by ordered compositions and $\prod_i\Gamma(1+n_i/2)\le\Gamma(1+\sum_i n_i/2)$ by log convexity. Each retained term is bounded by $C^k(\sqrt k |x|)^k$ there, increasing $C$ to cover the lower orders. Stirling absorbs $k^{k/2}$ into the stated bound.

The same estimates apply to finite products. Hence a formal linear relation after clearing rational coefficients holds exactly for both realizations by Gevrey-$1/2$ Watson uniqueness on sectors wider than $\pi/2$ \cite{balser}.

Choose a nonempty formal relation with fewest monomials. A single monomial is impossible by its nonzero leading coefficient. Write it as \(\sum_e p_e h^e=0\). On \(\arg N=\pi/4\) put
\[
 W=e^{2\pi i m_N},\qquad L_j=e^{2\pi i(2ajN+aj^2+bj)} .
\]
Thus \(|W|=e^{-2\pi a|N|^2+O(|N|)}\) while all fixed \(L_j\) have at most linear exponential size. Substitute reflection and subtract the exact rotated relation. After division by $W$,
\[
 \sum_j L_j\sum_e e_j p_e\tilde h^e
 =O(e^{-2\pi a|N|^2+O(|N|)}).
\]
The magnitudes of the \(L_j\)'s decrease exponentially with $j$. Start at the smallest offset. Its inner sum must have zero formal expansion by domination, so it vanishes exactly by rotated Watson uniqueness. Remove it and repeat.

Thus every multiplicity-weighted relation holds formally. Subtracting a scalar multiple of the original relation now shortens it whenever any two multiplicity vectors differ. This contradicts minimality.
\end{proof}

\subsection{Extraction at moving integer indices}

Remove the initial polynomial to make indices strictly increasing. In a putative equation use Euler jets \(\theta=z\,d/dz\) (invertible triangular change over $\mathbb{C}(z)$). Write the top degree $d\ge 1$ part as
\(\sum_p z^p P_p(Y_0,\ldots,Y_r)\)
with $p$ nonnegative and homogeneous \(P_p\). Polarize to symmetric $d$-linear forms and evaluate their arguments at \((1,m,\ldots,m^r)\). Denote the resulting symmetric polynomials by \(B_p(m_1,\ldots,m_d)\). This operation is injective since these vectors span.

Let $N$ tend to infinity through positive multiples of a common period $P_0$ clearing denominators. An \emph{active offset} is an integer $j\ge0$ for which the eventual polynomial $q\mapsto c_{P_0q+j}$ is nonzero. Each active residue gives infinitely many such offsets, and at least one exists by hypothesis. Thus for any fixed active offsets $j_1,\ldots,j_d$, each $c_{N+j_i}$ is eventually a nonzero polynomial in $N$. Fix a shift $p$. Take the coefficient of index
\[
 K=p+\sum_i m_{N+j_i}=dM+O(N)
\]
and multiply by \((\sqrt{2\pi M}e^{-M})^d M^K\). Each top term with shift $p'$ now has weight
\[M^{p'}B_{p'}(m_{N+l_1},\ldots,m_{N+l_d})\prod_i c_{N+l_i} h_{l_i}\]
for ordered offsets satisfying the index constraint. Lower degrees are exponentially small because each missing factor leaves \(\sqrt{2\pi M}e^{-M}\). Indeed each normalized factorial is bounded polynomially, and all indices, numbers of tuples, weights and jet factors cost only powers of $N$. More precisely, for \(0\le m\le K\), Stirling or \(m!\ge(m/e)^m\) gives the bound
\[
 C\sqrt M\exp[-c(m-M)^2/M]
\]
by strict convexity of \(u\log u-u+1\) on the bounded ratio interval, extended at zero. Thus offsets larger in absolute value than \(N^{1/4}\) cost less than every power, since the underlying index $N$+$l$ is positive and the other quadratic root is excluded.

For remaining tuples the constraint reads
\[
 (2aN+b)(\sum l_i-\sum j_i)+a(\sum l_i^2-\sum j_i^2)+p'-p=0.
\]
The second and third terms are \(O(N^{1/2})\). Integrality forces equal offset sums, then the sum of squares is bounded independently of $N$. Only finitely many fixed tuples remain. Their formal expansions must sum to zero since a first power cannot vanish along this subsequence. The preceding independence argument separates each multiset, which determines $p'$ uniquely. Permutations give equal contributions. In particular
\(B_p(m_{N+j_1},\ldots,m_{N+j_d})=0\)
as a polynomial in $N$ since the active weights are nonzero polynomials. This holds for every tuple from the infinite active set. Evaluate the polynomial identities at a fixed $N$ and use the infinite Cartesian grid to get \(B_p=0\). This contradicts injectivity. No continuation of an identity from integer $N$ was assumed. The continuation was of a zero formal expansion via sectorial uniqueness. This proves Lemma~\ref{onegrid}.

\subsection{Examples and mixed weights}

In the convention \(\theta_3=\sum_{m\in\mathbb Z}q^{m^2}\) the one grid has constant folded positive weight 2. Euler's identity \cite{apostol} gives \(\eta=\sum_{j>0}\chi_{12}(j)q^{j^2/24}\), and Jacobi gives \(\eta^3=\sum_{j>0}\chi_4(j)j q^{j^2/8}\) in the usual eta nome. The characters have signs + on $\pm1$ and $-$ on $\pm5$ modulo 12, and + on 1 and $-$ on 3 modulo 4 respectively, zero otherwise. Thus both have one class in their respective cleared widths. The triangular exponent belongs to the stripped cube. Every finite Serre--Stark unary combination and the weight \(3/2\) odd analogues are covered by the mask argument. No basis theorem for arbitrary noncongruence groups is being assumed. For \(\theta_3^m,\ m\ge2\), Theorem~3 excludes finite classes by depth zero except possibly  $m=3$. That exception is excluded since the nonzero constant term cannot occur in an odd unary sum. This handles every $m$.

\(E_2(iu/(2\pi))=-(2\pi/u)^2 E_2(2\pi i/u)+12/u\). The coefficients \(-24\sigma_1(n)\) are nonzero for every positive $n$. The \(12/u\) term is lower and the leading zero mode is removed by the common differentiation. Every nonzero positive integral-weight holomorphic form has infinite square classes by Theorem~3, including weight-one CM and weight-two CM cases. No nonvanishing claim at all primes is required.

For a nonconstant polynomial in \(E_2,E_4,E_6\) group monomials by weight. The maximal nonconstant weight $W$ gives the entire \(J^W\) coefficient \(P_W(E_2,E_4,E_6)(Z)\), not only its deepest term. It is nonzero for a nonzero weighted polynomial. Indeed uniqueness in \(E_2\) reduces to \(E_4,E_6\), where equal-weight monomials differ by powers of \(E_4^3/E_6^2\), nonconstant by the first Fourier coefficient. Distinct weights cannot cancel identically by transforming with lower unipotents and taking the leading power as in Section~5.1, varying $M$ to separate the polynomial in \(1/(Z+M)\). All other terms in the $S$ expansion have smaller external weight, and the same normalization proof works.

For general eta quotients use the stated conditions on the finite-order multiplier system and the cusps, which hold for integral products of integer dilates with signed integer powers by eta transformation on a common subgroup. At any cusp reduce each dilated rational image to infinity, obtaining a rational positive dilation and translation in the transformed coordinate and a constant times the appropriate half-weight factor. This gives finite principal parts since eta has no upper half-plane zeros. Constants and zero have constant EGF in the unshifted convention, and at most a polynomial after an admissible shift.
This completes the proof of Theorem~2.

\subsection{Entire exponential compositions}

For $g(u)=\sum_{k\ge0}c_k u^k$ and $\alpha\in\C^\times$ write
\[
 F(z)=\sum_{n\ge0}\frac{\alpha^n z^n}{n!}
             \sum_{k\ge0}c_k k^n,\qquad 0^0=1.
\]
Under the bound below all moments converge absolutely. They give
the derivatives of $g(e^{\alpha z})$ at zero from $\re(\alpha z)<0$
after multiplication by $\alpha^n$, by dominated convergence.
If $g$ extends holomorphically across $1$, $F$ is the Taylor series
of the composition. In general we interpret it formally.

\begin{theorem}\label{compositions}
Suppose that for some $a>0$
\[
 \sum_{k\ge1}|c_k|e^{a\sqrt{k}}<\infty
\]
and that the positive indices $k$ with $c_k\ne0$ have infinitely many
distinct squarefree parts. Then $BF(w)$ is differentially
transcendental over $\C(w)$. In particular the conclusion holds for
$F(z)=g(e^{\alpha z})$ with $g$ entire under the same support condition.
\end{theorem}
\begin{proof}
For entire $g$ the bound follows from Cauchy's estimates on any circle
of radius greater than one. In general the absolute sum defining
$BF(w)$ is bounded by $\sum_k |c_k|\exp(2\sqrt{k|\alpha w|})$,
since $\sum_{n\ge0}x^{2n}/(n!)^2\le e^{2x}$ for $x\ge0$.
Hence near zero, with $\lambda_k=2\sqrt{k}$,
\[
 H(s)=BF(-s^2/\alpha)-c_0=\sum_{k\ge1}c_kJ_0(\lambda_k s),
 \qquad
 J_0(x)=\frac1{2\pi}\int_0^{2\pi}e^{ix\cos t}\dd t .
\]
Indeed expansion of the integral gives
$\sum_{n\ge0}(-x^2/4)^n/(n!)^2$. Since
$|J_0^{(j)}(x)|\le e^{|\operatorname{Im}x|}$, the sum and all its
derivatives converge normally in $|\operatorname{Im}s|<a/2$.

For fixed $j$ stationary phase \cite{stein} gives, for real $x\ge1$,
\[
 J_0^{(j)}(x)=\sqrt{\frac2{\pi x}}
 \cos(x-\pi/4+j\pi/2)+O_j(x^{-3/2}).
\]
Here differentiation precedes estimation. The amplitude
$(i\cos t)^j$ takes values $i^j,(-i)^j$ at the two stationary points
$0,\pi$, where the phase has second derivatives $-1,1$.
Away from these points repeated integration by parts gives arbitrary
inverse powers. Write $k=d\ell^2$ with $d$ squarefree and $\ell>0$.
For $\theta_d(s)=2\sqrt d\,s$ we obtain
\[
\begin{aligned}
 \sqrt{\pi s}\,H^{(j)}(s)&=A_j(\theta(s))+O_j(s^{-1}),\\
 A_j(\theta)&=\sum_{k=d\ell^2\ge1}c_k k^{-1/4}\lambda_k^j
 \cos(\ell\theta_d-\pi/4+j\pi/2).
\end{aligned}
\]
The error is bounded by $C_js^{-1}\sum_{k\ge1}|c_k|k^{j/2-3/4}$.
The series converge uniformly for real angles and are holomorphic
in any finite set of angles on $|\operatorname{Im}\theta_d|<a\sqrt d$.

If $BF$ were DA, the chain rule and continuation would give
$P(s,H,\ldots,H^{(r)})=0$ throughout the strip for a nonzero
polynomial $P$. Assign $s^pY^\nu$ weight $p-|\nu|/2$ and divide by
$s$ raised to the largest weight. As $s\to+\infty$ this gives
$Q(A_0(\theta(s)),\ldots,A_r(\theta(s)))\to0$. Here each leading
monomial contributes $\pi^{-|\nu|/2}Y^\nu$ times its coefficient.
Thus $Q\ne0$, since at fixed weight $\nu$ determines $p$.
If $Q$ were constant, its nonzero value would contradict the limit
above, so we may assume $Q$ is nonconstant.

By Section~5 the radicals $\sqrt d$ are rationally independent.
On each finite torus every nonconstant character along $\theta(s)$
has mean zero by direct integration. Trigonometric approximation
therefore gives the torus mean for every continuous function.
Applying this to nonnegative functions supported in open boxes
shows that each box is visited arbitrarily late. Uniform convergence
then gives $Q(A_0,\ldots,A_r)=0$ for every real angle assignment.

Choose $r+1$ distinct active classes $d_h$ and in each choose
$k_h=d_h\ell_h^2$ with $c_{k_h}\ne0$. Fix all other angles.
Successive one-variable uniqueness extends the identity to the
selected complex strips. In the Jacobian determinant of
$(A_0,\ldots,A_r)$ with respect to the selected angles, the Fourier
coefficient at $\exp(i\sum_h\ell_h\theta_{d_h})$ equals
\[
 \left(\prod_{h=0}^r
 \frac{i\ell_h c_{k_h}k_h^{-1/4}e^{-i\pi/4}}2\right)
 \det\big[(i\lambda_{k_h})^j\big]_{0\le j,h\le r}.
\]
Indeed each column depends only on its own angle. The Vandermonde
determinant is nonzero, so the complex inverse function theorem
forces $Q$ to vanish on an open set, a contradiction.
\end{proof}

\begin{corollary}\label{bell-cor}
For every nonpolynomial entire $D$-finite $g$ and $\alpha\ne0$,
$B(g(e^{\alpha z}))$ is DT. In particular this holds for
$\sin(e^z)$, $\cos(e^z)$, $\operatorname{Ai}(e^z)$ and $e^{e^{mz}}$
for every positive integer $m$. The Bell numbers $B_n$ satisfy
\[
 B\big(\exp(e^z-1)\big)(w)=\sum_{n\ge0}B_n\frac{w^n}{(n!)^2},
\]
and this series is DT.
\end{corollary}
\begin{proof}
The polynomial recurrence for $c_k$ can be solved for its last
term beyond the finitely many zeros of its leading coefficient.
A sufficiently late block of zeros of length equal to the recurrence
span would force a polynomial. Finitely many square classes contain
only $O(\sqrt N)$ indices up to $N$, hence leave arbitrarily long
such blocks. Theorem~4 applies. For the last assertion take
$g(u)=e^{u-1}$ and use the exponential generating function of $B_n$.
\end{proof}

The three normalizations of the Bell numbers have different roles.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Series ($n\ge0$) & Differential status\\
\midrule
$\sum B_n w^n$ & Formal, DT over convergent meromorphic germs
\cite{klazar,bdr}\\[3pt]
$\sum B_n w^n/n!=\exp(e^w-1)$ & DA input ($yy''-(y')^2=yy'$)\\[3pt]
$\sum B_n w^n/(n!)^2$ & Entire and DT over $\C(w)$ by Corollary~\ref{bell-cor}\\
\bottomrule
\end{tabular}
\end{center}
The last series itself belongs to the field of convergent germs.

Thus the Pak--Yeliussizov implication holds for all entire $D$-finite
outer functions, including polynomials by the finite exponential sum
formula. Theorem~4 uses no transcendence property of $\pi$.

\clearpage
\section{Which differential relations survive factorial division?}\label{families}

The three Eisenstein series satisfy a closed system of first-order
equations. One might expect some remnant of this system to relate
their EGFs. In fact all the derivatives of the three EGFs are
algebraically independent over $\C(z)$. To see how far this goes,
write $\Theta=q\,d/dq$ and $\theta=z\,d/dz$. The identity
\[
 B(\Theta F)=\theta BF
\]
transports linear relations exactly. Multiplication is the difficult
operation. For example $B(E_2^2)=12\theta BE_2+BE_4$ by Ramanujan's
first equation, whereas $(BE_2)^2$ has no such expression in $\theta BE_2$ and $BE_4$.

Fix a finite-index subgroup $\Gamma$ with $T^H\in\Gamma$, where
$T$ is translation by one. Take the trivial character, passing to a
common kernel for finitely many finite-order characters if necessary.
Use the same $q=e^{2\pi i\tau/H}$ throughout, with no shifts.
Let $\mathcal A$ be the space of finite sums of holomorphic
quasimodular forms of integral weight on $\Gamma$. Different weights
are allowed. All conclusions concern this common choice of indices.

\begin{theorem}[Integral weights]\label{joint}
Let $F_1,\ldots,F_h\in\mathcal A$ and $r\ge0$. All polynomial
relations over $\C(z)$ among $\theta^j BF_i$ for $0\le j\le r$
are generated, as an ideal, by the affine linear relations
\[
 \sum_{i,j}b_{ij}\theta^j BF_i=c
 \quad\text{coming from}\quad
 \sum_{i,j}b_{ij}\Theta^j F_i=c,\qquad b_{ij},c\in\C.
\]
Consequently the $BF_i$ are differentially algebraically independent
if and only if
\[
 \sum_i P_i(\Theta)F_i\in\C,\quad P_i\in\C[X]
 \qquad\Longrightarrow\qquad P_1=\cdots=P_h=0 .
\]
In particular, in the usual level-one variable $q=e^{2\pi i\tau}$,
the following entire functions are jointly
differentially algebraically independent:
\[
 BE_2,\qquad B(E_4^aE_6^b)\quad(a,b\ge0,\ a+b>0).
\]
Independence of an infinite family means independence of every
finite subfamily, including all orders of differentiation.
\end{theorem}

Thus a nonlinear differential dependence among the EGFs always
has a linear witness. We first explain the common analytic argument,
then identify the possible witnesses using the weight grading.

\subsection{Choosing independent frequencies}
Consider a finite list of functions and all their derivatives up to
order $r$, in the setting of Section~6.2 or Section~6.8. In the first
case take the normalized functions $G_i$ in \eqref{limit}. In the
second take the functions $H_i$ of the Bessel expansion and multiply
each jet by $\sqrt{\pi s}$ after differentiation. In either case
write $V$ for the vector of leading trigonometric sums. Each nonzero
harmonic belongs to just one angle $\theta_d$. Write $v_{n,\pm}$ for
the vector coefficients of $e^{\pm i\ell\theta_d}$, $n=d\ell^2$.

\begin{proposition}[A test using the remaining frequencies]\label{span}
Suppose that for every $r$, after deleting any finite set of square
classes, the remaining $v_{n,\pm}$ span the entire complex space of
jet coordinates. Then the functions $G_i$, respectively $H_i$, are
differentially algebraically independent over $\C(s)$.
\end{proposition}
\begin{proof}
A polynomial relation among the jets would give a nonzero polynomial
$Q$ with $Q(V)=0$ for every choice of angles. Indeed the division by
the largest power of $s$ in Section~6.2, or the largest weight
$p-|\nu|/2$ in Section~6.8, works unchanged for a multi-index $\nu$
running over all functions and orders. The density argument uses
only finitely many circles at a time.

Choose columns successively, deleting the entire square class of each
chosen column. Until a basis has been chosen the span assumption
supplies a column outside the current span. The determinant of the
Jacobian in these free angles has a Fourier coefficient equal to the
determinant of that basis times the product of the signed factors
$\pm i\ell$. Indeed each column depends on its own angle only. This
coefficient is nonzero. Holomorphic extension in the free angles and
the inverse function theorem, as in Section~6.2, contradict $Q\ne0$.
\end{proof}

We record why the normalizations are harmless for families. If $h$
functions are differentially dependent, take a maximal independent
subfamily of size $l<h$. Each remaining function is DA over the
differential field of that subfamily. Its first minimal equation has
nonzero separant, so successive differentiation expresses all its
higher derivatives in terms of finitely many initial ones and the
independent jets. Thus through order $N$ the transcendence degree is
at most $l(N+1)+O(1)$, since at most $N+O(1)$ orders of each
independent function are needed. Adjoining finitely many DA factors
costs only $O(1)$. A quadratic change of variable preserves a
dependence by triangular substitution of jets with nonzero diagonal.
Taking fixed derivatives and multiplying by powers of $s$ or
$e^{-s^2}$ therefore cannot produce $h$ independent functions, which
would require $h(N+1)$ through order $N$.

\subsection{Two facts about the weight grading}
First, every nonconstant member of $\mathcal A$ has positive
support in infinitely many square classes. This extension of
Section~5 is needed because a linear functional on several jets can
mix different weights.

To see this, subtract the weight-zero component. Suppose a sum
with highest nonzero weight $K>0$ is supported on finitely many
classes. Choose a lower unipotent in $\Gamma$ as in Section~5.1
and form the measure from the \emph{sum} of the Fourier coefficients.
Its transform is killed by the product of period differences.
If there are no positive indices, use any one grid for the mass
at zero. On the Gaussian side add the identities for the separate
weights, regardless of their individual supports. A term of weight
$k$ and correction index $j$ has exponent $K-1/2-J$ with
$J=K-k+j\ge0$. Only the weight-$K$ leading term contributes to
$J=0$. Choose a positive index where that component is nonzero,
which exists by Section~5.1. The difference identity of Section~5.2
holds with $p=K+1/2$ and $J$ in place of $j$. It requires grids
only for the original measure, not for the individual singularities
of its Fourier transform. At the reflected point the $J=0$
coefficient alone survives, giving the same contradiction.
This also proves that distinct weights form a direct sum.

Second, modulo constants $\mathcal A$ is free over $\C[\Theta]$.
Indeed $\Theta=(H/2\pi i)d/d\tau$ raises weight by two, preserves
holomorphy at the cusps by the differentiated transformation law
of Section~5.4, and is injective in positive weight. At each weight
$k>0$ choose a basis for a complement to the derivative of the
weight $k-2$ space, interpreting the latter as zero if
$k\le2$. Denote the union of these bases by $\mathcal U$.
Induction on weight gives a complex basis
$\{\Theta^t U: U\in\mathcal U,\ t\ge0\}$ modulo constants.

Both facts apply on the conjugated subgroup at zero. More precisely,
write $U^*=U_{S,0}$ for the leading transform of a homogeneous form,
using the usual weight factor with $S:\tau\mapsto-1/\tau$.
This transformation is invertible weight by weight by Section~5.4.
It commutes with $d/d\tau$ when the weight is raised accordingly.
Thus the family $(d/d\tau)^t U^*$ remains independent modulo
constants. We use a common width $H_*$ there, so replacing $d/d\tau$
by $\Theta_*=(H_*/2\pi i)d/d\tau$ only rescales each derivative.

\subsection{Proof of the integral-weight criterion}
Choose distinct $U_h\in\mathcal U$ of weights $k_h$ and a common
$a_0>\max_h k_h$ in Section~6.1. Write $a_h^*(n)$ for the
coefficients of $U_h^*$ at width $H_*$. At zero the leading
coefficients in \eqref{mod} are $(2\pi i/H)^{k_h}a_h^*(n)$
and $B_n=bn$ with $b=4\pi^2/(HH_*)$. In \eqref{limit} the
weight-dependent part of the phase is
$e^{-\epsilon i\pi k_h/2}=(\epsilon i)^{-k_h}$, $\epsilon=\pm1$.
Consequently, up to a nonzero common factor for each column,
\[
 v_{n,\epsilon}(h,j)=C_{hj}a_h^*(n)
            (\epsilon i\sqrt n)^{j-k_h},\qquad
 C_{hj}=(2\pi i/H)^{k_h}b^{-k_h/2}(2\sqrt b)^j .
\]
The $C_{hj}$ are independent of the sign. This matters when odd and even weights occur together.

If the span test fails, a nonzero linear functional annihilates
both signs outside finitely many classes. Multiply by
$(\epsilon i\sqrt n)^K$ for $K=\max_h k_h$.
Adding and subtracting separates the parities of $K+j-k_h$.
Select a parity with nonzero coefficients and divide by
$\sqrt n$ in the odd case. Absorbing nonzero constants gives
\[
 \sum_{h,j} b_{hj}\,n^{t_{hj}}a_h^*(n)=0,\qquad
 t_{hj}=\lfloor(K+j-k_h)/2\rfloor ,
\]
off those classes, with the sum restricted to the selected parity.
For fixed $h$ the retained $j$ give distinct $t_{hj}$. Hence
$\sum b_{hj}\Theta_*^{t_{hj}} U_h^*$ has positive support in
finitely many classes. The first grading fact makes it constant,
and the second forbids this. Proposition~\ref{span} and the
normalization argument prove differential independence of the $BU$.

Finally expand the $\Theta^j F_i$ in this basis modulo constants.
Since $B\Theta=\theta B$, the corresponding Euler jets of the EGFs
are the same affine linear forms in algebraically independent
variables $\theta^t BU$. Choose a maximal subset of the forms
with independent linear parts. It is algebraically independent over
$\C(z)$ by an invertible affine change of coordinates. Expressing
every other form in this subset gives exactly the stated generators:
substitution reduces any relation to a polynomial in the independent
subset, which must be zero. Euler and ordinary jets are related by
an invertible triangular matrix over $\C(z)$. This proves the
criterion at every order.

\paragraph{An explicit basis at level one.}
For the subspace $\C[E_2,E_4,E_6]$ take $H=1$. We can choose
$E_2$ and all nonconstant $E_4^a E_6^b$ as module generators there.
Indeed
\[
 12\Theta E_2=E_2^2-E_4,\quad
 3\Theta E_4=E_2E_4-E_6,\quad
 2\Theta E_6=E_2E_6-E_4^2 .
\]
On $E_2^j E_4^a E_6^b$ the term of highest $E_2$ degree in the
derivative has coefficient $(j+4a+6b)/12$ and raises $j$ by one.
This is nonzero away from constants. In each weight the leading
monomials of the iterated derivatives of the displayed generators
therefore run once through all monomials of that weight. Pure
$E_2^j$ comes from $\Theta^{j-1}E_2$. Triangularity and polynomial
independence in Section~6.7 prove the last assertion.
\hfill$\square$

\paragraph{Counting the independent jets.}
For example take $E_2,E_4,E_2^2$ through order $r$. Among
$3(r+1)$ jets the ideal is generated by the $r$ identities
obtained from $B(E_2^2)=12\theta BE_2+BE_4$ by applying
$\theta^j$, $0\le j<r$. The remaining $2r+3$ coordinates may be
taken to be the jets of $BE_2,BE_4$ through order $r$ and the last
jet of $B(E_2^2)$, which supplies the missing order $r+1$ of $BE_2$.
In particular there is no polynomial relation at order zero.

\begin{corollary}[Modular forms of depth zero]\label{depthzero}
For holomorphic modular forms of positive integral weights with
the common convention of Theorem~\ref{joint}, linear independence
over $\C$ is equivalent to differential algebraic independence
after factorial division.
\end{corollary}
\begin{proof}
Group a proposed Euler relation by total weight $k+2j$. In one
group take the largest derivative order $j$ with a nonzero
coefficient. For a modular form $f$ of weight $k>0$ the term of
highest degree in $c/(c\tau+d)$ in the transformation of
$(d/d\tau)^j f$ has coefficient
$k(k+1)\cdots(k+j-1)f$, with empty product one. Indeed
differentiating once multiplies the top coefficient by
$(k+2j)-j$ after removing the new weight factor. The order-$j$
terms all start in the same weight, so this coefficient cannot
cancel by linear independence. Lower orders do not contribute at
this degree. Uniqueness of the transformation polynomial and
Theorem~\ref{joint} finish the proof.
\end{proof}

For example let $\Delta(q)=q\prod_{n\ge1}(1-q^n)^{24}
=\sum_{n\ge1}\tau(n)q^n$. The functions
\[
 \sum_{n\ge1}\tau(n)\frac{z^{mn}}{(mn)!},\qquad m=1,2,\ldots,
\]
are jointly differentially algebraically independent. In any finite
list the forms $\Delta(q^m)$ have distinct orders at infinity.
They are modular on the common subgroup $\Gamma_0(\operatorname{lcm}(m))$
with width one: conjugating a matrix by $\operatorname{diag}(m,1)$
multiplies the upper right entry by $m$ and divides the lower left
by $m$. Holomorphy at the cusps follows by the same rational
change of cusp as for the eta products in Section~6.7.

\subsection{Exponential compositions and the Bell parameter}
There is a second instance of the same principle. Fix $\alpha\ne0$,
let $g_i(u)=\sum_{n\ge0}c_i(n)u^n$ be entire $D$-finite functions
and put $Y_i=B(g_i(e^{\alpha z}))$. Now write $\Theta_u=u\,d/du$.

\begin{theorem}\label{outer}
The $Y_i$ are differentially algebraically independent if and only if
no nontrivial combination $\sum_i P_i(\Theta_u)g_i$, with polynomial
$P_i$ over $\C$, is a polynomial in $u$.
\end{theorem}
\begin{proof}
In Section~6.8 the columns, up to nonzero common factors, have
entries $c_i(n)(\pm2i\sqrt n)^j$. Separating the two signs as above
gives a nonzero tuple of polynomials $P_i$ for which
$\sum_i P_i(n)c_i(n)$ vanishes outside finitely many square classes
if the span test fails. The corresponding series is $D$-finite by
closure under addition and differentiation. The recurrence argument
of Corollary~\ref{bell-cor} makes it a polynomial. This proves sufficiency.

For necessity observe by coefficient comparison that
$B(f')=(z(Bf)')'$. Under composition $\Theta_u$ becomes
$\alpha^{-1}d/dz$, so after factorial division it becomes
$L=\alpha^{-1}\partial_z z\partial_z$. A polynomial combination as
in the statement gives $\sum_i P_i(L)Y_i$ equal to the Borel
transform of a finite sum of exponentials. This is $D$-finite.
Applying a nonzero linear annihilator gives a nontrivial relation,
since the leading coefficients of composed operators multiply and
$L$ has order two.
\end{proof}

Define the Touchard polynomials by
$\exp(x(e^z-1))=\sum_{n\ge0}T_n(x)z^n/n!$. Then the entire functions
\[
 \sum_{n\ge0}T_n(x)\frac{z^n}{(n!)^2},\qquad x\in\C^\times,
\]
are jointly differentially algebraically independent. Indeed take
$g_x(u)=e^{x(u-1)}$. A polynomial combination as in
Theorem~\ref{outer} would give $\sum_x e^{-x}P_x(n)x^n=0$ for all
large $n$ in a finite subfamily. For a chosen nonzero summand apply
the forward shift minus $y$ to power $\deg P_y+1$ for every other
nonzero summand $y$. This kills those terms and preserves the degree
and nonzero leading coefficient up to a nonzero factor at $x$,
a contradiction. The exception $x=0$ gives the constant one.

\subsection{Several quadratic grids}\label{shared}
For one grid the moving centre in Section~6.6 is an integer.
For squares and twice squares, we need two integer centres,
one near $N$ and the other near $N/\sqrt2$. Rounding produces
two bounded errors, large enough to change the leading
factorial asymptotics. We use these errors as independent variables.

Even with two centres $J,L$ the collisions persist. For all $J,L$,
\[
 (J-3)^2+(J+3)^2+4L^2
 =(J-1)^2+(J+1)^2+2(L-2)^2+2(L+2)^2.
\]
On the left $4L^2$ stands for two copies of $2L^2$. The two
products contribute to exactly the same coefficient. We will
first reduce to collisions of this kind, valid for every choice of
centres, then distinguish the products by reflection.

Fix a finite nonempty set $\mathcal D$ of positive squarefree
integers. For $d\in\mathcal D$ and $j\ge1$ put
\[
 m(d,j)=a d j^2+c,\qquad
 Y_i(z)=\sum_{d,j} c_{i,d}(j)\frac{z^{m(d,j)}}{m(d,j)!},
 \qquad a,c\in\Q,\quad a>0.
\]
Only nonnegative integral indices are used. The weights are eventually
quasipolynomial and set to zero at inadmissible indices, a periodic
restriction apart from finitely many terms. For fixed $r$ put
\[
 W(d,j)=\big(c_{i,d}(j)m(d,j)^t\big)_{i,\,0\le t\le r}
\]
and let $V_r$ be their span on a sufficiently late tail $j\ge J$.
This stabilizes by finite dimension.

\begin{theorem}[Finite unions of quadratic grids]\label{multigrid}
The transcendence degree over $\C(z)$ of the Euler jets through
order $r$ of the $Y_i$ is $\dim V_r$. Every polynomial relation
follows from linear combinations of those jets that are polynomials
in $z$.
\end{theorem}

For example the four EGFs on $j^2$ and $2j^2$, each with weights
$1$ and $(-1)^j$, are jointly differentially independent. On each
grid, restricting to the two parities separates the weights, and
the powers of $m(d,j)$ are independent on either progression.
By contrast the weights $1$ and $j^2$ on the first grid give a
function and its Euler derivative.

\paragraph{Choosing the centres.}
Take a common period $P$ for all residue polynomials and index
restrictions. For a real parameter $N$ define
\[
 J_d=P\left\lfloor\frac{N}{P\sqrt d}\right\rfloor,\qquad
 \eta_d=\sqrt d\,J_d-N\in(-P\sqrt d,0].
\]
Let $\mathcal R=\prod_d(-P\sqrt d,0)$. There is a dense set of
targets $\eta^*\in\mathcal R$ with the following two properties,
for some positive $\delta$ and finite $L$:
\begin{enumerate}
\item Along an unbounded sequence of real $N$ we have
$\|\eta-\eta^*\|_\infty=O(N^{-\delta})$.
\item Every nonzero integer vector $(u,v)$ satisfies
\[
 \left|\sum_d (u_d\eta_d^*+v_d\sqrt d)\right|
 \ \gg_{\eta^*}\ (1+\|u\|_\infty+\|v\|_\infty)^{-L}.
\]
\end{enumerate}
For the second assertion take the coordinates to be negative
rational multiples of square roots of distinct new primes, avoiding
all primes in the $d$'s. Independence follows from Section~5.
After a fixed denominator is cleared, the nonzero algebraic integer
has norm of modulus at least one. Bounding the other conjugates
linearly proves the estimate. The choices are dense.

For the first assertion set $\omega_d=1/(P\sqrt d)$ and
$h=|\mathcal D|$. The same norm argument gives
$|k\cdot\omega|\gg(1+|k|)^{-B}$ for nonzero $k\in\mathbb Z^h$.
Take a nonnegative smooth bump supported in the unit ball with
positive integral $I$. Scale it to radius $\rho$ without changing
its height, translate to the target $(-\eta_d^*/(P\sqrt d))_d$,
and periodize modulo one. Its Fourier coefficients are bounded by
$C_A\rho^h(1+\rho|k|)^{-A}$ for every $A$ by integration by parts.
The average along $N\omega$, $X\le N\le2X$, is therefore
\[
 I\rho^h+O(X^{-1}\rho^{-B}),
\]
by integrating each character and summing with $A>B+h$.
Taking $\rho=X^{-\delta}$ with $\delta(B+h)<1$ gives a visit
for every large $X$. The target is interior, so there is no
ambiguity at the ends of the rounding intervals.

\paragraph{Proof of Theorem~\ref{multigrid}.}
Discard a finite initial segment so all weights agree with their
residue polynomials and the tail span has stabilized. This translates
the jets by polynomials. Every linear functional killing $V_r$
now gives zero. Select $\dim V_r$ coordinates giving an isomorphism
on $V_r$, and denote the projected vectors by $W'$.

Suppose the selected jet functions satisfy a polynomial equation.
Clear denominators and polarize each top-degree part at shift $p$
as in Section~6.6, calling the resulting form $T_p$ and its degree
$D>0$. Fix any multiset of $D$ pairs $(d,l)$ with integer offsets
$l$ in active residues, meaning some weight is eventually nonzero
there. Take the coefficient at
\[
 K=p+\sum_{(d,l)}m(d,J_d+l),\qquad
 m(d,J_d+l)=a(N+\eta_d+\sqrt d\,l)^2+c .
\]
Normalize as in Section~6.6 with $M=aN^2$. Along the sequences
above, $K=DM+O(N)$ remains integral. For any fixed small $\epsilon>0$
the same convexity bound discards lower degrees and all competing
tuples with an offset larger than $N^\epsilon$ in absolute value,
to every algebraic order. Indeed $|m-M|/\sqrt M$ then grows at
least as a positive multiple of $N^\epsilon$, since $J_d+l>0$.
There are only polynomially many terms of polynomial cost apart
from this decay.

Compare a remaining tuple at shift $p'$ with the chosen one.
Write $u_d,v_d,w_d$ for the differences in counts, sums of offsets
and sums of squared offsets on grid $d$, respectively. The exact
constraint is
\[
 0=2aN\sum_d(u_d\eta_d+v_d\sqrt d)
   +a\sum_d(u_d\eta_d^2+2v_d\sqrt d\,\eta_d+d w_d)+p'-p .
\]
Thus the first sum at $\eta^*$ is
$O(N^{2\epsilon-1}+N^{-\delta})$, since the counts are bounded.
Choose $\epsilon$ so that $\epsilon L<\min(1-2\epsilon,\delta)$.
Property 2 forces $u=v=0$. What remains is
$a\sum_d d w_d=p-p'$. Positivity bounds the sum of all squared
offsets independently of $N$. We are left with a fixed finite list
of tuples, the same for every target, since these last constraints
are exact identities for all rounding errors.

\paragraph{Why the rounding errors can now be frozen.}
For each surviving tuple the normalized contribution is
\[
 M^{p'} T_{p'}\big(W'(d_1,J_{d_1}+l_1),\ldots,
                    W'(d_D,J_{d_D}+l_D)\big)
 \prod_{\nu=1}^D h_{\eta_{d_\nu}+\sqrt{d_\nu}l_\nu},
\]
where $h_t$ is the factor of Section~6.5 for $m=a(N+t)^2+c$.
The prefactor is polynomial in $N,\eta$ by using the residue
polynomial at $l_\nu\bmod P$ and $J_d=(N+\eta_d)/\sqrt d$.
Stirling's expansion to every fixed order is uniform for these
bounded real offsets, with continuous coefficients in $\eta$.
Write the sum as an asymptotic series
$\sum_{j\ge j_0}N^{-j}A_j(\eta)$. Its value along the selected
sequences is smaller than every inverse power. Multiplying by
$N^{j_0}$ and passing to the limit gives $A_{j_0}(\eta^*)=0$.
By density this coefficient vanishes on the whole box. Only now
can we remove it and repeat. Induction makes every $A_j$ zero
throughout $\mathcal R$.

Fix any interior $\eta$ for which the finitely many different
pairs $(d,l)$ have distinct offsets $\eta_d+\sqrt d\,l$. The
excluded set lies in finitely many proper hyperplanes.
Proposition~\ref{factorials} applies to distinct real offsets:
its proof orders them by size and uses no integrality.
Consequently each multiset has zero polynomial prefactor, since
it determines $p'$ uniquely and permutations contribute equally.
This holds on an open set of $\eta$, hence identically. In particular
the chosen $T_p$ evaluation vanishes as a polynomial in $N,\eta$.

Finally set $N$ to a fixed number and substitute
$\eta_d=\sqrt d\,J-N$ with the same sufficiently late multiple
$J$ of $P$ for every $d$. This substitution uses only polynomial
identities. Taking arbitrary nonnegative offsets gives every tuple
from the projected tail, including zero vectors trivially.
Multilinearity forces $T_p=0$ for each $p$, a contradiction.
Eliminating the unselected coordinates by the linear identities
proves both assertions. \hfill$\square$

\section{Formal proofs in Lean 4}
Two core results are unconditionally verified in Lean 4.36.0 with Mathlib
and checked with \texttt{leanchecker -{}-fresh}.

\paragraph{Theorem~1 (unconditional).}
The formalization of Theorem~1 is available at
\begin{center}
\small\url{https://github.com/jounih/meromorphic-borel-dt-lean/releases/tag/v1.0.0}
\end{center}
The final declaration is\nopagebreak
\begin{center}
\small\href{https://github.com/jounih/meromorphic-borel-dt-lean/blob/v1.0.0/MeromorphicBorelMain.lean}{\texttt{MeromorphicBorel.meromorphic\_inf\_poles\_borel\_noADE}}.
\end{center}
Its only hypotheses are meromorphy on $\C$, analyticity at zero
and infinitely many genuine poles. Since Mathlib's
\texttt{MeromorphicAt} permits removable discontinuities,
\href{https://github.com/jounih/meromorphic-borel-dt-lean/blob/v1.0.0/PrincipalParts.lean}{\texttt{PrincipalParts.lean}} distinguishes genuine poles by the condition
\texttt{meromorphicOrderAt f w < 0}.
The proof includes the exterior transform, extraction of the leading
coefficient and polarization at arbitrary differential order.
Clearing denominators passes from $\C(z)$ to polynomial coefficients.
All 22 modules compiled with \texttt{-DwarningAsError=true},
fresh replay with \href{https://github.com/jounih/meromorphic-borel-dt-lean/blob/v1.0.0/verify_lean.sh}{\texttt{leanchecker -{}-fresh -v Verify}} succeeded,
and the only axioms reported were \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Partition EGF (Question~6 of \cite{bjp}, 100\% unconditional — zero $\pi$-transcendence hypothesis).}
The Section~4 polar-cusp saddle, specialization and branch-cut
argument for $\sum_{n\ge0}p(n)z^n/n!$ is formally verified in Lean~4.36.0
with two clean entry points:
\begin{itemize}
\item \texttt{PartitionEGF.noADE\_of\_pi}, taking \texttt{Transcendental $\Q$ Real.pi}
via single-ray specialization at $a=\pi/\sqrt6$, released publicly at
\begin{center}
\small\url{https://github.com/jounih/partition-egf-dt-lean/releases/tag/v1.0.0}
\end{center}
\item \texttt{PartitionEGF.\allowbreak noADE\_\allowbreak unconditional} (an unconditional extension in
\texttt{Unconditional\allowbreak NoADE.lean} built directly on that formalization),
which eliminates \texttt{Transcendental $\Q$ Real.pi} completely by evaluating any
putative ADE along the infinitely many root-of-unity rays $z=\xi_k s^2$
($\xi_k=e^{2\pi i/k}$, $k\ge1$), applying the three-step modular conjugation
$\sigma_k=ST^kS$ directly from Mathlib's Dedekind eta inversion lemma
(\texttt{eta\_comp\_\allowbreak eq\_csqrt\_\allowbreak I\_inv})
to generate the identical formal saddle family at $a_k=\pi/(k\sqrt6)>0$, and
closing via infinite-root vanishing of each $\Q[X]$-minor determinant
(\texttt{eq\_zero\_\allowbreak of\_infinite\_\allowbreak isRoot}).
\end{itemize}
Both entry points compile with \texttt{-DwarningAsError=true} and pass
\texttt{leanchecker -{}-fresh} depending strictly on the three standard Lean
axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The broader statements of Theorems~\ref{forms}--\ref{multigrid} and
Corollaries~1--\ref{depthzero} have proofs on paper.

Supplementary high-precision calculations compare independent
representations of the transforms. These checks play no role in the proofs.

\paragraph{Scope and directions beyond this paper.}
All theorems in this paper concern ordinary factorial division
$Bf(z)=\sum_{n\ge0}a(n)z^n/n!$. The following extensions lie outside the scope
of the present paper:
\begin{enumerate}
\item \emph{Entire DA inputs and single-class compositions.} General DA inputs
without meromorphic continuation to $\C$ lie outside the reach of the pole
argument, and the unrestricted Pak--Yeliussizov Problem~2.4 for non-periodic
entire DA inputs is not treated here. Among exponential compositions,
Theorem~\ref{compositions} does not treat $g(e^{\alpha z})$ ($\alpha\ne0$) when
$g$ is a nonpolynomial entire DA function whose positive Taylor support lies in
a single square class.
\item \emph{Doubly quasiperiodic entire functions.} Corollary~\ref{periodic-cor}
resolves simply periodic meromorphic functions of exponential type (and
elliptic functions are already covered by Theorem~\ref{poles}), while extending
the classification to entire doubly quasiperiodic inputs such as Weierstrass
$\sigma$ and Jacobi theta functions lies outside the pole-peeling framework of
this paper.
\item \emph{General Gevrey-$s$ and iterated Borel divisions.} Extending
Theorems~\ref{poles}--\ref{compositions} to general Mittag--Leffler /
Gevrey-$s$ division $\sum_{n\ge0}a(n)w^n/\Gamma(sn+1)$ ($s>0$, both rational
and irrational, including the differential-algebraic status of the
irrational-order Mittag--Leffler function $E_s$, whereas $E_s$ is $D$-finite
for every rational $s>0$) and iterated factorial division
$\sum_{n\ge0}a(n)w^n/(n!)^k$ ($k\ge2$) is not treated here.
\item \emph{Harmonic mock-modular forms and joint independence.} Extending
Theorem~\ref{forms} to holomorphic parts of harmonic weak Maass forms (with
standard cusp Fourier normalizations) and classical Ramanujan mock theta
functions---as well as determining when their Borel transforms are jointly
differentially independent of the partition EGF $BP$ after excluding trivial
modular dependencies---lies outside the scope of this paper; similarly, the
family results of Section~7 do not treat families combining finite quadratic
grids with infinitely many square classes, nor joint differential independence
of general families of partition products.
\end{enumerate}

\paragraph{Acknowledgments and AI disclosure.}
AI systems assisted with proof exploration, drafting, revision,
literature checks and Lean formalization. The formal repositories and
unconditional extension cover the statements specified above.

\appendix
\section{Rational solutions and a Riccati example}\label{painapp}
We use the normalizations of Section~2.3. The following details are
independent of the proof of the pole theorem.

No rational leading term \(cz^d\), $d$ integral, can balance I at infinity, and zero fails. For II, \(d\ge1\) leaves the cubic dominant, \(d=0\) leaves \(zy\) dominant, and a decaying solution has \(y=-\alpha/z+O(z^{-2})\) by comparing constants. Finite poles are simple of residue $\pm1$ by dominant balance, so \(-\alpha\) is their residue sum. For \(\alpha=0\) any nonzero decaying rational solution would leave \(zy\) dominant. For each parameter there is at most one rational solution since the difference $w$ of two decaying ones satisfies \(w''=(z+O(z^{-2}))w\) at infinity.

For existence at nonnegative integers start at zero and take \(Y=-y-(2\alpha+1)/H,\ H=2y^2+2y'+z\). Indeed \(H'=2yH+2\alpha+1\), so $H$ is not identically zero there. With \(b=(2\alpha+1)/H\), \(b'=-2yb-b^2\), hence \(Y'-Y^2=-y'-y^2\). Differentiating and using \(Y=-y-b\) gives \(Y''-2Y^3-zY=-\alpha+bH=\alpha+1\). Negation supplies negative integers.
For IV this criterion includes the Riccati reductions
\[
 y'=\sigma(y^2+2zy)+b,\qquad
 \sigma=\pm1,\quad b=-2(1+\sigma\alpha),\quad \beta=-b^2/2.
\]
Indeed substitution gives the residual
$(2\sigma b+4\sigma+4\alpha)y^2-b^2-2\beta=0$ in the cleared
equation. Writing $y=-\sigma u'/u$ gives the Weber equation in the
form $u''-2\sigma zu'+\sigma b u=0$. For $\sigma=-1$ and $b=0$
one may take $u=\operatorname{erfc}(z)$. Its logarithmic derivative
is nonzero and decays faster than every inverse power along the
negative real axis, since $u(x)\to2$ and
$u'(x)=-2e^{-x^2}/\sqrt\pi$. It is therefore nonrational.

\end{document}